\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{xcolor}
\definecolor{ink}{gray}{0}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Kevin Cui},pdftitle={Partition rank of four-term progressions and linear orthogonal arrays}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newtheorem{rem}[thm]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}

\newcommand{\sr}{\operatorname{sr}}
\newcommand{\prk}{\operatorname{pr}}

\newcommand{\codim}{\operatorname{codim}}

\newcommand{\ind}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}

\begin{document}
\setlength{\abovedisplayskip}{8pt plus 3pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 3pt minus 3pt}
\setlength{\abovedisplayshortskip}{1pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 3pt minus 2pt}
\begin{center}
{\LARGE\bfseries Partition rank of four-term progressions\\[2pt] and linear orthogonal arrays\par}
\vspace{8pt}
{\large Kevin Cui\par}
\end{center}
\begin{abstract}
The indicator of the ordered four-term arithmetic progressions in $\F_p^n$ has partition rank $p^n$ over every field for every prime $p\ge5$. The same conclusion holds for finite abelian groups of odd order except possibly in characteristic three when three divides the order. We prove a dimension bound for linear families of trilinear forms, using interpolation and semistable contractions. A criterion based on Jordan chains leads to a generalization. Every linear four-column orthogonal array of index one and strength two over $\F_p^n$, $p\ge5$, has indicator of partition rank $p^n$ over every field. For support exactly the four-term relation in $\F_p^n$ we obtain full rank with arbitrary nonzero coefficients for $1\le n\le5$. In characteristic $p$, any nonzero weighting depending only on the common difference has rank greater than $(1-e^{-1/3})p^n$, even if whole difference classes are deleted.
\end{abstract}

\section{The four-term progression tensor}

For a function of several variables over a field $K$, its \emph{partition rank} $\prk_K$ \cite{Naslund} is the least number of terms in an expression as a sum of products of functions on complementary, nonempty sets of variables. Each summand may use a different bipartition. The \emph{slice rank} $\sr_K$ permits only products with one side a singleton. In three variables they coincide. Throughout, the input sets are finite and nonempty. A tensor on sets of size $N$ has both ranks at most $N$ by expansion along one axis. Independent linear maps on its axes cannot increase either rank.

\begin{thm}\label{thm:main}
Let $p\ge5$ be prime, $n\ge1$, $G=\F_p^n$ and $N=p^n$. Over every field $K$, the indicator $A$ of
\[
    \{(x,x+h,x+2h,x+3h):x,h\in G\}\subseteq G^4
\]
has $\prk_K(A)=N$.
\end{thm}

We include constant progressions. The field $K$ need not contain $\F_p$. The entries of $A$ are zero and one. Multiplying by $\prod_{i=0}^3 u_i(x_i)$ with each $u_i$ nowhere zero preserves the answer by invertible changes of basis. The trivial case $n=0$ has rank one. Small primes do change the problem. For example, when $p=2$ the indicator factors as $\ind_{x_0=x_2}\ind_{x_1=x_3}$.

\subsection*{Context}

Call a tensor \emph{faithful} if it is nonzero on every progression and zero elsewhere. Karingula and Lovett \cite[Theorem~3]{KL} prove that for progressions of length at least four in any finite abelian group, every faithful tensor has full slice rank. They ask for the asymptotic minimum \emph{partition} rank among all such faithful realizations \cite[Section~1.3]{KL}. For the standard four-term indicator we obtain the exact value in each dimension. We also prove that every faithful realization in dimensions one through five has full partition rank over every field (Theorem~\ref{thm:box}). The minimization over arbitrary nonzero coefficients in unbounded dimension remains open in matching characteristic. Two further results concern the ambient group and the weights.

\begin{thm}\label{thm:odd}
Let $G$ be a finite abelian group of odd order and let $K$ be a field. If $\operatorname{char}K\ne3$ or $3\nmid |G|$, the ordered four-term progression indicator on $G$ has partition rank $|G|$.
\end{thm}

\begin{thm}\label{thm:rate}
Let $G=\F_p^n$ with $p\ge5$ and $\operatorname{char}K=p$. Give each progression of difference $d$ the coefficient $w(d)$ and put zero elsewhere. For every function $w:G\to K$ not identically zero, the resulting tensor has partition rank greater than $(1-e^{-1/3})p^n$.
\end{thm}

Thus for fixed $p$ even the minimum over this whole class has exponential rate $p$. Theorem~\ref{thm:absolute} gives a slightly stronger constant, and Theorem~\ref{thm:diff} gives a complementary degree-dependent estimate. In the proof the full indicator reappears over a quotient, through a bound that transfers fractional matchings from its contraction spaces.

Why can a change in the allowed partitions matter? In our range of primes any two terms determine the progression. All three two-versus-two flattenings are permutation matrices of size $N^2$. A slice contributes rank at most $N$ to one such flattening, yielding the slice bound. Yet a single allowed product, for instance $\ind_{x_0=x_2}\ind_{x_1=x_3}$, can contribute rank $N^2$ in the $01\mid23$ flattening. This is the obstruction from the three additional bipartitions. A strict separation of the ranks already occurs for the order-four determinant tensor \cite{LM}.

Over $\C$, the normalized indicator has flat spectra of ranks $N$ on one-versus-three cuts and $N^2$ on two-versus-two cuts. The purity bound of Barez \cite[Theorem~3 and Section~11]{BC} therefore gives $N^2/(4N+3)$ and hence the correct exponential rate. Theorem~\ref{thm:main} includes the modular case, where multiplicative characters of the additive group no longer separate points. The nonmodular case also follows quickly from the three-variable theorem of Grenfell \cite[Theorem~15 and the discussion after Corollary~16]{Gr}, as shown below.

\subsection*{The modular argument}

Fix a partition decomposition with $r$ terms, $s$ of which isolate the fourth input. Contracting that input by a vector in the common kernel of the $s$ factors gives a trilinear form of slice rank at most $r-s$. The kernel has dimension at least $N-s$. The task is to find a contraction of slice rank at least $N-s$ \emph{inside this particular subspace}.

We first prove a dimension bound for linear families of trilinear forms. It uses vector polynomial interpolation in translates of a subspace and a count of the ranks lost at distinct parameter values. We then take a lowest-degree part of the progression form. Its symmetries split the fourth space by parity of degree. Each parity space is irreducible, so the dimension bound inside one of them suffices. The remaining issue is to exhibit, in both spaces, a contraction whose support has a fractional perfect matching in every product basis. We obtain them by controlling how multiplication moves along Jordan chains. Except for a direct argument over a group of size five, this proves Theorem~\ref{thm:main}.

The same chain argument also applies when a contraction is supported on a product of small sets. Section~\ref{sec:box} uses this observation for faithful weights. Section~\ref{sec:groups} treats carries in cyclic groups. The local argument allows arbitrary cross-ratios, giving in Section~\ref{sec:oa} the full partition rank of the indicator of $(x,y,x+y,x+Ly)$ whenever $L,I-L$ are automorphisms and the coefficient characteristic is at least five. Sections~\ref{sec:strong} and~\ref{sec:diff} use a fractional version of interpolation to handle difference weights.

\subsection*{A reduction in other characteristics}

\begin{prop}\label{prop:coprime}
Let $G$ be a finite abelian group of odd order invertible in $K$, and let $k\ge3$. If a tensor on $G^k$ is supported on ordered arithmetic progressions, its partition rank is at least the number of its nonzero diagonal entries.
\end{prop}
\begin{proof}
For three variables reindex the middle input by multiplication by $-2$. The support lies in the zero-sum relation, so by \cite[Theorem~15]{Gr} its slice rank is at least its fractional matching number. The nonzero diagonal entries before reindexing give a matching of the asserted size. For a self-contained verification restrict to the projections of this matching on the three axes, treating the empty matching separately. Over an algebraic closure, the characters of $G$ separate labels since $|G|$ is invertible. Multiplying the basis vectors of each axis by the same character preserves the restricted tensor. Its joint character spaces are lines, so the perfect matching in these bases gives semistability by Lemma~\ref{lem:flag} below. An original decomposition also works after field extension, so the bound holds over $K$.

For $k>3$ start with $r$ partition terms, $s$ isolating the last axis. In the common kernel of these $s$ factors choose a vector with at most $s$ zero coordinates, by setting every free coordinate to one in a row reduction. Contracting the last axis leaves partition rank at most $r-s$. A prefix determines its extension, so at most $s$ nonzero diagonal entries are lost. Induction proves the bound.
\end{proof}

For coefficients depending only on the difference, a nonzero value at $d_0$ can be moved onto the entire diagonal by translating input $i$ by $i d_0$, with indexing from zero. Thus this case too has full rank under the hypotheses of Proposition~\ref{prop:coprime}.

\section{A bound for a linear family of trilinear forms}\label{sec:interpolation}

Work over an infinite field $K$. We treat tensors as multilinear forms on test spaces. A trilinear form $B$ has slice rank at most $r$ precisely when it vanishes on $E_1\times E_2\times E_3$ with $\sum_i\codim E_i\le r$. Indeed, take the common kernels of the one-variable factors on each axis. Conversely, in bases extending bases of the $E_i$, every nonzero entry uses an index outside some $E_i$. Grouping the entries by such an index gives the slices.

A \emph{fractional perfect matching} assigns nonnegative real masses to support triples with total mass one at each vertex of each axis. Its total mass is $N$ for format $N\times N\times N$. We call $B$ \emph{semistable} if its support in every product basis has a fractional perfect matching. Over an algebraically closed field this is the support criterion for semistability under the product of the special linear groups. Over other fields we refer only to bases over the given field. For this viewpoint see \cite[Appendix~A]{CLZ} and \cite[Section~4]{Der}. We use only the stated combinatorial definition. A semistable form has slice rank $N$, by the vanishing criterion.

\begin{thm}\label{thm:family}
Let $v\mapsto B_v$ be a linear family of trilinear forms of format $N\times N\times N$, parametrized by a nonzero finite-dimensional space $V$. Suppose that
\begin{enumerate}
\item a finite group $\Gamma$ acts irreducibly on $V$ and $\sr(B_{gv})=\sr(B_v)$ for all $g\in\Gamma$ and $v\in V$,
\item $B_\lambda$ is semistable for some $\lambda\in V$.
\end{enumerate}
For every subspace $W\le V$,
\[
              \max_{w\in W}\sr(B_w)\ \ge\ N\,\frac{\dim W}{\dim V}.
\]
\end{thm}

The good parameter $\lambda$ need not belong to any translate of $W$. We will construct a polynomial with leading coefficient $\lambda$ taking values in translates of $W$ at many points.

\subsection{Counting rank losses at specializations}

\begin{lem}\label{lem:roots}
Suppose $B(T)$ is a trilinear form with polynomial coefficients of degree at most $d$ and $[T^d]B(T)$ is semistable. At distinct points $z_1,\ldots,z_b\in K$ we have
\[
                    \sum_{j=1}^b\bigl(N-\sr(B(z_j))\bigr)\le Nd.
\]
\end{lem}
\begin{proof}
We give the elementary distinct-point instance of interpolation bases needed here. For the general theory see \cite[Section~7]{JNSV}. First consider one $N$-dimensional space $X$ with subspaces $E_j$. There are vector polynomials $f_1,\ldots,f_N$ with $f_l(z_j)\in E_j$ whose leading vectors form a basis and whose degrees sum to $\sum_j\codim E_j$.

Start with a constant basis and impose the conditions successively. At the current point the values still form a basis, since all earlier steps were invertible at every unused point. Process the columns in order of nondecreasing degree. Keep the pivots of their values modulo $E_j$, subtracting combinations of earlier pivots from nonpivots to make the latter zero modulo $E_j$. The leading vectors undergo only triangular operations within equal degrees and stay independent. Finally multiply each pivot column by $T-z_j$. This increases the degree sum by $\codim E_j$ and preserves every previous condition.

Choose vanishing spaces $E_{ij}$ for $B(z_j)$ of total codimension $\sr(B(z_j))$ and apply this construction on all three axes. Write $d_{il}=\deg f_{il}$. For every edge $(l_1,l_2,l_3)$ of $[T^d]B$ in the three leading bases, the scalar polynomial
\[
       B(T)\big(f_{1l_1}(T), f_{2l_2}(T), f_{3l_3}(T)\big)
\]
has degree exactly $d+\sum_i d_{il_i}$ and vanishes at all $b$ points. Sum the inequalities $\sum_i d_{il_i}\ge b-d$ against a fractional perfect matching. This gives $N(b-d)\le\sum_{i,l}d_{il}=\sum_j\sr(B(z_j))$.
\end{proof}

\begin{ex}
Full slice rank of the leading form does not suffice in Lemma~\ref{lem:roots}. For distinct $z_1,z_2,z_3$ consider
\[
        (T-z_1)e_{100}+(T-z_2)e_{010}+(T-z_3)e_{001}
\]
in format $2\times2\times2$, with $e_{ijk}$ the coordinate tensors. The leading form has slice rank two since each one-axis flattening has rank two. Each specialization at a $z_i$ has slice rank one. The total loss three exceeds the proposed bound two. In the displayed basis a perfect fractional matching would need mass one on each of the three triples.
\end{ex}

\subsection{Interpolation in translates of a subspace}

\begin{lem}\label{lem:interp}
Let $\Gamma$ act irreducibly on $V$ as in Theorem~\ref{thm:family}, let $0\ne W\le V$ and put $\alpha=\dim W/\dim V$. For each positive integer $L$ there are $b\ge L$ distinct $z_j\in K$ and $g_j\in\Gamma$ such that
\[
        \bigoplus_{j=1}^b g_j W \longrightarrow V^L,\qquad
        (v_j)_j\longmapsto\Big(\sum_j z_j^t v_j\Big)_{0\le t<L}
\]
is onto. With $V,\Gamma,W$ fixed one may achieve $\limsup_{L\to\infty} b/L\le 1/\alpha$.
\end{lem}
\begin{proof}
Write $U=W^\perp\subset V^*$, with the contragredient action. For every subspace $D\le V^*$,
\begin{equation}\label{eq:average}
            \mathbb E_g\dim(D\cap gU)\le (1-\alpha)\dim D.
\end{equation}
Here the average is real. The left side minus the right side, $F(D)$, is supermodular. Indeed, for every subspace $H$ we have
$(D\cap H)+(D'\cap H)\subseteq (D+D')\cap H$.
Consequently $F(D)+F(D')\le F(D+D')+F(D\cap D')$. There are only finitely many possible values. The sum of two maximizers is a maximizer, so there is a unique largest maximizer. By invariance it is $\Gamma$-invariant. The dual is irreducible by taking annihilators, and $F(0)=F(V^*)=0$, proving \eqref{eq:average}.

The kernel of the dual map consists of $V^*$-valued polynomials $P$ of degree $<L$ satisfying $P(z_j)\in g_jU$. With some conditions already imposed, let $\mathcal L_d$ be the solution space of degree at most $d$ and $a_d=\dim\mathcal L_d$, with $a_{-1}=0$. At a fresh point $z$ the image of evaluation on $\mathcal L_d$ has dimension $a_d-a_{d-1}$, since the kernel is exactly $(T-z)\mathcal L_{d-1}$. By \eqref{eq:average} a new condition $P(z)\in gU$ lowers $a_d$ in expectation by at least $\alpha(a_d-a_{d-1})$.

For $0<\theta<1$ put $\Psi=\sum_{d=0}^{L-1}\theta^d a_d$. Since
\[
       \sum_{d=0}^{L-1}\theta^d(a_d-a_{d-1})
        =(1-\theta)\Psi+\theta^L a_{L-1},
\]
some single choice of $g$ gives a new potential at most $\rho\Psi$, where $\rho=1-\alpha(1-\theta)$. Initially $\Psi\le\dim V/(1-\theta)^2$. As soon as $\rho^b\dim V/(1-\theta)^2<\theta^{L-1}$, the integer $a_{L-1}$ is zero. Writing $b_*(L)$ for the shortest possible length, we obtain $\limsup_{L\to\infty} b_*(L)/L\le\log\theta/\log\rho$. Now let $\theta\uparrow1$. The dimension of the target forces $b\ge L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Assume $W\ne0$. Take $v_j\in g_jW$ in Lemma~\ref{lem:interp} mapping to $(0,\ldots,0,\lambda)$. The polynomial
\[
        P(T)=\sum_{j=1}^b v_j\prod_{i\ne j}(T-z_i)
\]
has degree $b-L$ and leading coefficient $\lambda$. Indeed, dividing by $\prod_i(T-z_i)$ and expanding at infinity gives coefficient $\sum_j z_j^t v_j$ at $T^{-t-1}$. Also $P(z_j)\in g_jW$. Applying Lemma~\ref{lem:roots} to $B_{P(T)}$ yields
\[
          b\max_{w\in W}\sr(B_w)\ge\sum_j\sr(B_{P(z_j)})\ge NL.
\]
Let $L\to\infty$ and use the bound on $b/L$.
\end{proof}

\section{Weighted flags and a degree obstruction}\label{sec:stable}

Throughout this section $K$ is algebraically closed and the three test spaces have the same positive dimension $N$. We use an elementary flag argument so that a matching verified in suitably chosen bases will suffice. It is the optimal-flag principle used in \cite{Gr}, in the form needed here.

\begin{lem}\label{lem:flag}
Suppose a group acts diagonally in fixed bases on the three test spaces of $B$, preserving $B$ up to nonzero scalars. To prove semistability it suffices to check all bases refining the three decompositions into joint character spaces.
\end{lem}
\begin{proof}
In a product basis give labels on each axis real costs with sum zero on that axis. Let $\mu$ be the minimum cost sum on the support. By convex separation, a nonzero $B$ fails semistability precisely if $\mu>0$ for some bases and costs. Indeed, the vector of three uniform probability measures must be in the convex hull of the three point masses associated to each edge.

In that case minimize the sum of squares of the costs subject to $\mu\ge1$. A minimum exists, since there are only finitely many supports and for each the constraints are closed. The constraints depend only on the increasing weighted flags, whose subspaces are spanned by vectors of cost at most a given threshold. A new adapted basis vector is a combination of vectors of no larger cost.

Any two flags admit a common adapted basis. For flags $F_i,G_j$ take, in each $F_i\cap G_j$, a basis of a complement to $(F_{i-1}\cap G_j)+(F_i\cap G_{j-1})$. Induction on $i+j$ and the dimension formula give the claim. Thus two minimizing weighted flags can be expressed in common bases, where averaging the costs preserves feasibility. Strict convexity forces them to agree. The unique minimizing flags are invariant under every product transformation preserving the form up to a nonzero scalar, even if these transformations do not commute. Each invariant subspace is a sum of its intersections with the character spaces, since polynomials in diagonal operators project onto the distinct joint characters. Choosing adapted bases separately in these spaces would contradict the assumed matching property. The zero form plainly does not pass that property.
\end{proof}

Two consequences will be useful. A direct sum of semistable trilinear forms is semistable. Scale the first and second spaces of each summand independently and the third by the inverse product, then use the lemma and add the matchings. In particular a diagonal form with all diagonal entries nonzero is semistable. Also, if the support already has a fractional perfect matching and all joint character spaces are lines, semistability follows immediately.

\subsection{A small quotient ring}

For the remainder of the section assume $\operatorname{char}K=p\ge5$ and set $q=p-1=2m$. The following elementary computation will give a common obstruction to instability in two settings. In one we know a second equation on the support. In the other a symmetry bounds the length of certain Jordan chains.

\begin{lem}\label{lem:binary}
Let $0\le r,s,t\le q$, $1\le k\le p$, and let $b_1,b_2,b_3\in K$ be distinct. If the quotient
\[
 \frac{K[x,y,z]}{(x^{r+1},y^{s+1},z^{t+1},x+y+z,(b_1x+b_2y+b_3z)^k)}
\]
is nonzero in degree $D$, then with $R=r+s+t$,
\[
       2D\le R\quad(D<p),\qquad D\le R-(2p-1-k)\quad(D\ge p).
\]
Thus $2D\le R$ when $k=m+1$, or when $r,s,t\le m$ even with $k=p$ (the last relation then being redundant).
\end{lem}
\begin{proof}
Eliminating $z$ gives powers $l_i^{k_i}$ of four pairwise nonproportional binary linear forms, with exponents $r+1,s+1,t+1,k$. For $D<p$ let $\varphi$ be a nonzero functional on degree $D$ of the quotient. The binary form $\varphi((ux+vy)^D)$ is nonzero since the binomial coefficients are units. At the projective point corresponding to $l_i$ it vanishes to order at least $\max(0,D+1-k_i)$, by expanding in a transverse direction. The first three orders sum to at least $3D-R$, proving the first claim.

For $D\ge p$ work in $A=K[x,y]/(x^p,y^p)$. Complementary monomials give a perfect pairing in degrees $D,2q-D$ into degree $2q$. Thus a nonzero form of degree $2q-D$ annihilates all $l_i^{k_i}$ in $A$, by pairing also against their multiples. The annihilator of $l_i^{k_i}$ is $(l_i^{p-k_i})$, by taking $l_i$ as a coordinate. Since $2q-D<p$, these four divisibilities hold in the polynomial ring, so $2q-D\ge\sum_i(p-k_i)$. This proves the second claim. For $k=m+1$ use $R\le3q=2(2p-1-k)$. For $r,s,t\le m$ we have $D\le r+s<p$.
\end{proof}

\subsection{The cost of moving along a chain}

Suppose $B$ is a nonzero unstable form. Take the minimizing costs in the proof of Lemma~\ref{lem:flag} and a basis adapted to the resulting flags. Write $f_i(a)$ for the cost of a basis vector and call an edge active if its cost sum is one. Write $B_*$ for the form retaining just the active entries.

In each adapted basis there is a probability distribution on the active edges with marginal probabilities
\begin{equation}\label{eq:press}
                 b'_i(a)=1/N+\kappa f_i(a),\qquad \kappa>0 .
\end{equation}
Indeed project the uniform marginal tuple onto the convex hull of edge marginal tuples. Write the projection as the uniform tuple plus $z\ne0$. The nearest-point inequality gives $z\cdot e\ge\|z\|^2$ on every edge tuple $e$, with equality on the edges used by the projection. The costs $z/\|z\|^2$ are feasible and have minimum norm by Cauchy--Schwarz applied to the projection. Here $z$ has sum zero on each axis and is orthogonal to the uniform tuple. Uniqueness gives \eqref{eq:press} with $\kappa=\|z\|^2$. This reasoning applies again after any basis change within each cost level.

Let $D_i$ be an operator on the $i$th test space, viewed also as acting on the threefold tensor product. We write $B(D_1+D_2+D_3)=0$ to mean that $B$, as a functional on this product, annihilates the image of the sum. For any nonzero matrix entry of $D_i$ call the target cost minus the source cost its increase.

\begin{lem}\label{lem:chain}
Suppose $B(D_1+D_2+D_3)=0$ and the largest increase over all three matrices is $a>0$. Let $N_i$ be the part of $D_i$ of increase exactly $a$. For an unstable $B$ as above, each of the following conditions is impossible.
\begin{enumerate}
\item $N_i^{m+1}=0$ for each $i$.
\item $N_i^p=0$ for each $i$, and $B\,P(b_1D_1+b_2D_2+b_3D_3)=0$ for some distinct $b_i$ and some monic polynomial $P$ of degree $m+1$.
\end{enumerate}
\end{lem}
\begin{proof}
Restrict the equation on $B$ to sources of total cost $1-a$. All terms of smaller increase vanish. Thus $B_*(N_1+N_2+N_3)=0$, since on other source costs this identity is automatic. In case 2 the same argument on sources of total cost $1-(m+1)a$ shows
\[
              B_*(b_1N_1+b_2N_2+b_3N_3)^{m+1}=0.
\]

Choose homogeneous Jordan chains for $N_i$ inside the cost grading. For clarity, for each $j$ choose homogeneous representatives of a basis of
\[
      (\ker N_i\cap\operatorname{im} N_i^{j-1})/
                   (\ker N_i\cap\operatorname{im} N_i^j)
\]
and lift them $j-1$ steps homogeneously. The resulting chains are independent by applying the largest remaining number of steps in a putative relation and using independence of the endpoints. Their lengths sum to the space dimension by telescoping. All of these changes are within cost levels.

On a product of chains of lengths $r+1,s+1,t+1$, reorder axes and their associated coefficients so that $r\le s\le t$. Identify the chain positions starting at zero with exponents of $x,y,z$. Then the $N_i$ act by multiplication by these variables modulo their pure powers. The equations on $B_*$ hold on every input, so $B_*$ kills the ideal of the indicated relations, including all their multiples. In case 1 we have $t\le m$ and only need the sum relation. In case 2 we have $t\le q$ and both relations. By Lemma~\ref{lem:binary}, every active triple has sum of positions at most $(r+s+t)/2$.

Subtract from each position the midpoint of its own chain. The sum of the resulting three numbers has nonpositive expectation on the distribution from \eqref{eq:press} in these bases. Yet each nontrivial chain makes a positive contribution to this expectation because the costs, hence the marginal probabilities, strictly increase along it. Indeed, for a chain of width $r$ the contribution is $\kappa a\sum_{j=0}^r(j-r/2)^2$. At least one chain is nontrivial by the choice of $a$. This contradiction proves the lemma.
\end{proof}

\section{Faithful weights in low dimensions}\label{sec:box}

Write $G=\F_p^n$, $n\ge1$, $p\ge5$, $q=p-1=2m$, $b=m+1$ and $N=p^n$. Put $s_n=b^n+nmb^{n-1}$, the number of words with at most one digit outside a prescribed alphabet of size $b$.

\begin{thm}\label{thm:box}
Over every field every faithful weighting $T$ of the four-term relation on $G$ satisfies $\prk_K(T)\ge\min(N,4s_n+2)$. In fact $\prk_K(T)=N$ for $1\le n\le5$.
\end{thm}

The displayed bound suffices through dimension four. To reach dimension five we quantify how much is lost on enlarging one alphabet. Write $\sigma(B)$ for the minimum over all product bases of the maximum mass of a fractional matching of the support, with mass at each vertex at most one. Thus $\sigma(B)=N$ means semistability for three axes of size $N$.

\begin{lem}\label{lem:box}
Work over an algebraically closed field of characteristic $p$. For distinct $b_i\in\F_p$ put $Y=\sum b_iX_i$. Let a trilinear form $B$ on $G$ be supported on $X_1+X_2+X_3=0$ with $Y$ in a product of sets of size at most $b$. If its support contains a perfect matching then $B$ is semistable.

If one set is enlarged to size $k\in[b,p]$ and the support contains an entire fibre of $Y$ in the zero-sum relation, then $\sigma(B)\ge N(4p-2k)/(3p)$.
\end{lem}
\begin{proof}
We detail a threshold version of the chain argument. If $\sigma(B)<u\le N$, minimize $\|f\|^2$ over all product bases and nonnegative costs $f$ such that every edge costs at least $\tau=1+(\sum f)/u$. Feasibility follows by scaling a fractional cover of cost less than $u$, using linear programming duality. As in Lemma~\ref{lem:flag}, a minimum exists and any adapted basis works. In each such basis there is a probability distribution on edges of cost $\tau$ with marginal vector $v$ satisfying
\[
                     f=\kappa(v-1/u)_+,\qquad \kappa>0 .
\]
Indeed minimize $\|z\|^2$ for $z=(v-1/u)_+$ over all marginal vectors, taking positive parts entrywise. Then $z\ne0$ and $z\cdot e\ge z\cdot v$ for each edge tuple $e$, by differentiating towards $e$. Thus $z/\|z\|^2$ is feasible, with equality on edges used. Conversely $1\le f\cdot(v-1/u)\le f\cdot z$, proving the assertion.

For a digit let $D_i$ multiply by that digit of $X_i$. We have $B(D_1+D_2+D_3)=0$. If the largest increase $a$ is positive then $N_i^p=0$ by taking the increase $pa$ in $D_i^p=D_i$. Also $B$ kills a monic polynomial in $\sum b_iD_i$ with the allowed digits as roots. On a digit of alphabet size at most $b$ take degree $b$, repeating roots as needed. The proof of Lemma~\ref{lem:chain} applies unchanged with active cost $\tau$ in place of one. Indeed, the marginal probabilities still strictly increase along every nontrivial chain, since costs increase and all but possibly the first are positive. Thus such digits preserve all low-cost spaces. If every digit does, the simultaneous eigenvalues separate the labels, and the flags are coordinate flags. A perfect matching then contradicts the cost constraints. This proves the first assertion with $u=N$.

For the enlarged alphabet first take $n=1$ and $u=(4p-2k)/3$. A positive increase must occur. Use the same chains with polynomial degree $k$ and put $h=2p-1-k$. On chains of widths $r_i$ an active triple has sum of positions at most
\[
 \max\left(\tfrac12\sum r_i,\ \sum r_i-h\right)
 \le\sum_i\max(r_i/2,r_i-h/3)
\]
by Lemma~\ref{lem:binary}. On a chain of width $r>0$ and marginal mass $M$, the sum $\sum_{j=0}^r jv_j$ exceeds $Mr/2$ by strict increase. It also exceeds $r(r+1)/(2u)$ since $v_j>1/u$ for $j>0$. This is at least $M(r-h/3)$, as $M\le1$ and
\[
 r(r+1)-2u(r-h/3)=(r-u)^2+(r-u)+u/3\ge0.
\]
Single vertices contribute zero. Summing contradicts the bound on active triples.

For $n>1$ take threshold $p^{n-1}u$. The flags split by the other $n-1$ digits since their multiplication operators preserve them. Fix those digits of the assumed fibre value. Varying the corresponding digits of $X_1$ gives $p^{n-1}$ disjoint block triples, since the $b_i$ are distinct. Each carries a one-digit form with a perfect matching. In adapted bases split by the blocks we can add their matchings of mass $u$, contradicting the threshold.
\end{proof}

\begin{lem}[Cyclic windows with blocks]\label{lem:window}
On each of three axes group the labels into $p$ blocks of size $M$, indexed by $\F_p$. Suppose a trilinear form is supported on block triples $c_1+c_2+c_3=0$. If a perfect matching of block triples carries forms having a fractional matching of mass at least $u$ in every product basis, its slice rank is at least $pu$.
\end{lem}
\begin{proof}
We extend the scalar windows of \cite[Theorem~11]{Gr}. Let the form vanish on $E_1\times E_2\times E_3$. For axis $i$, write $E_i[I]$ for the vectors of $E_i$ supported in blocks $I$. Let $D_i(c,L)$ be the space of values in block $c$ of vectors in $E_i[[c,c+L]]$, where the interval is cyclic and $0\le L<p$. At $L=p$ use the entire block. Choose a basis in each block adapted to these nested spaces, recording the entry time $a_i(c,j)$ of basis vector $j$. Then
\[
 \sum_{c,j}a_i(c,j)=\sum_{L=0}^{p-1}\sum_c(M-\dim D_i(c,L))=p\codim E_i .
\]
Indeed $\dim D_i(c,L)$ is the difference of the dimensions for intervals $[c,c+L]$ and $[c+1,c+L]$. For fixed right endpoint the differences telescope.

On a nonzero entry of any matched block triple in these bases, the three times sum to at least $p$. Otherwise lift all three vectors into the respective windows at their entry times. Only the initial blocks can contribute, since the three nonnegative offsets must sum to zero modulo $p$. This contradicts vanishing. Sum against a matching of mass $u$ in each of the $p$ triples. The capacities give $p\sum_i\codim E_i\ge p^2u$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:box}]
By Proposition~\ref{prop:coprime} work in characteristic $p$ over an algebraic closure. Suppose a partition decomposition has length $r<N$. Pick any axis, isolated by $s$ terms. On contracting by a vector in the common kernel of those factors the slice rank is at most $r-s$.

The three remaining forms in the initial value and difference have a unique dependence up to scalar, with all coefficients nonzero. Absorb these by relabelling to get $X_1+X_2+X_3=0$. The omitted label is $Y=\sum b_iX_i$ with distinct coefficients. If two agreed, subtracting a multiple of the dependence would make the omitted form proportional to another. Thus every nonzero coordinate of a contracting vector contributes an entire fibre, since each triple determines the omitted label.

Take alphabets of sizes $k,b,\ldots,b$ with $b\le k\le p$. Let $\Omega_k$ consist of words outside their alphabet in at most one position. If $s<|\Omega_k|$ choose a nonzero kernel vector supported there. Pick a nonzero coordinate with an exceptional digit if possible, and use that digit as the block index in Lemma~\ref{lem:window}. If none exists use the first digit of any nonzero coordinate. Fixing the selected digit of $Y$ gives a perfect matching of block triples. Within each such triple all remaining digits of $Y$ lie in their alphabets. Each block contains a full fibre at the chosen remaining digits. By Lemmas~\ref{lem:box} and~\ref{lem:window},
\[
 r-s\ge N\quad(k=b),\qquad r-s\ge N(4p-2k)/(3p)\quad(k\ge b),
\]
with scalar blocks immediate. In particular every axis has $s\ge|\Omega_b|=s_n$. At least two types of balanced cuts also occur. Otherwise flatten along the only balanced cut used, choosing any if absent. Each term has matrix rank at most $N$, but the flattening is an invertible weighted permutation matrix of size $N^2$. This proves the stated lower bound.

Put $x=1/p$. The fraction $s_n/N$ decreases with $n$ and is at least $(n+1)/2^n$, by counting words with at most one exception of probability $m/p<1/2$. Thus $n\le4$ is settled. For $n=5$ take the least $s$, so $3N/16\le s<N/4$. Choose $k=\lfloor3p/4\rfloor\ge3(p-1)/4$. Then
\[
 \frac{|\Omega_k|}N=\frac{pb^4+4kmb^3}N
  \ge\frac{(1+x)^3(4-5x+3x^2)}{16}>\frac14,
\]
since $(1+3x)(4-5x)>4$. Hence $r\ge s+5N/6>N$, a contradiction.
\end{proof}

\begin{ex}\label{ex:sharpbox}
The alphabet size for semistability in Lemma~\ref{lem:box} is sharp. In one dimension take $|\Lambda|=m+2$, $g(d)=\prod_{u\notin\Lambda}(d-u)$ and
\[
              B(X,Y,Z)=\ind_{X+Y+Z=0}\,g(Y+2Z).
\]
For fixed $d\in\Lambda$ the triples $(-d+h,d-2h,h)$ form a perfect matching. In monomial test bases the entries of total degree at most $3m$ all vanish. Indeed the sum over $(d,h)$ is then of a polynomial of degree at most $3m+(m-1)<2q$. Assign cost $j-m$ to exponent $j$ on each axis. All three cost sums are zero but every support triple has positive cost. Thus the form is unstable.
\end{ex}

\section{A trilinear contraction in each parity}\label{sec:local}

Here we construct the semistable contractions used in the interpolation bound. We work over an algebraically closed field $K$ of characteristic $p\ge5$, with $q=p-1=2m$. Put $R_1=K[Z]/(Z^p)$. For $\lambda\in K\setminus\{0,1\}$ define a form on $R_1^4$ by
\begin{equation}\label{eq:normalized}
 T_\lambda(f_1,f_2,f_3,f_4)
   =[X^qY^q]\prod_{i=1}^4 f_i(L_i),\qquad
              (L_1,L_2,L_3,L_4)=(X,Y,X+Y,X+\lambda Y).
\end{equation}
The product is taken modulo $X^p,Y^p$, so each substitution is well defined. Write $C_h=T_\lambda(\cdot,\cdot,\cdot,h)$. Its entry at $(a,b,c)$ in the monomial bases for $h=Z^d$ is zero unless $a+b+c+d=2q$, in which case it equals
\begin{equation}\label{eq:loc}
                   [u^{q-b}](1+u)^c(1+\lambda u)^d .
\end{equation}

The grouped tensor product $D\boxtimes C_h$ has each input space of $D$ tensored with $R_1$. Barez \cite[Theorem~A]{BS} proves that products preserve semistability over arbitrary fields in the geometric sense. We prove the needed special case together with the local assertion, using only the flag and chain arguments above.

\begin{prop}\label{prop:local}
If $D$ is semistable on three spaces of equal positive dimension, then $D\boxtimes C_h$ is semistable for each of the following choices
\[
 h=Z^m,\qquad\text{or}\qquad h=Z^d+Z^{q-d}\quad
                      (d\ge0,\ 2d\le m-2).
\]
Thus $1+Z^q$ works in every characteristic under consideration. An odd choice is available for $p\ge7$, namely $Z^3$ for $p=7$ and $Z+Z^{q-1}$ for $p\ge11$.
\end{prop}

\subsection{Reflection of exponents}

Take $\eta=b(\lambda-1,\lambda-\lambda^2,-\lambda,1)$ with $b\ne0$. Then $\sum_i\eta_i L_i^2=0$. Define
\[
           \mathcal F_i Z^a
            =\frac{\eta_i^{q-a}}{(q-a)!}Z^{q-a}.
\]
The four transformations together preserve $T_\lambda$ up to a nonzero scalar. To check this, introduce $s_i^p=0$ and $E(z)=\sum_{a=0}^q z^a/a!$. We have
\[
 \mathcal F_i f(Z)=[s_i^q]f(s_i)E(\eta_i s_i Z),
 \qquad
 [X^qY^q]\prod_i E(\eta_i s_i L_i)=\frac{U^q V^q}{(q!)^2},
\]
where $UX+VY=\sum_i\eta_i s_iL_i$. Indeed first split each exponential into its $X$ and $Y$ factors using $s_i^p=0$, then combine like factors using $X^p=Y^p=0$.

The change $s\mapsto(s_1,s_2,U,V)$ has determinant $\eta_3\eta_4(\lambda-1)\ne0$. In the truncated ring it acts on the one-dimensional top degree by a nonzero scalar. In extracting the top coefficient of $U^q V^q\prod_i f_i(s_i)$ we can therefore set $U=V=0$ in the product of the $f_i$ and extract $[s_1^q s_2^q]$. These equations give $s_3=s_1+s_2$ and $s_4=s_1+\lambda s_2$, proving the claim. We will also use
\[
       \mathcal F_i Z\mathcal F_i^{-1}=\eta_i^{-1}\partial_Z,
\]
where $Z$ acts by multiplication. This follows directly on monomials.

\begin{proof}[Proof of Proposition~\ref{prop:local}]
For $h=Z^m$ the fourth reflection preserves its line. In the binomial case choose $b$ with $b^{q-2d}=(q-d)!/d!$, so the fourth reflection again preserves that line. Hence the other three reflections preserve $C_h$ up to a scalar. This form is nonzero, as seen at $(q,q-d,0)$ with $d=m$ in the monomial case.

Suppose $B=D\boxtimes C_h$ is unstable. Its minimizing flags are invariant under the reflections acting on the $R_1$ factors. They are also invariant under simultaneous scaling $Z\mapsto uZ$, for all $u\in K^\times$ in the monomial case, and for $u^\ell=1$ with $\ell=q-2d$ in the binomial case. Choose bases adapted to the flags and split by these scaling characters. Their labels are the exponents in the first case and exponents modulo $\ell$ in the second, since $p\nmid \ell$.

Apply the chain argument with $D_1,D_2,D_3$ multiplication by $Z,Z,-Z$ on the three local factors. We have $B(D_1+D_2+D_3)=0$ by $L_1+L_2=L_3$. The largest cost increase $a$ is positive. Otherwise every flag subspace is invariant under multiplication by $Z$ and, by reflection, under differentiation. The operator $Z\partial_Z$ separates all exponents $0,\ldots,q$. The two operators connect adjacent exponents in both directions, so each flag subspace must be $W\otimes R_1$ for some subspace $W$ on the corresponding axis of $D$. In product bases adapted to those flags, the costs depend only on the labels of $D$. Fixing a nonzero entry of $C_h$ would give costs on $D$ with zero sum on each axis and positive cost on every edge, contradicting its semistability.

We show that the parts $N_i$ of increase $a$ satisfy $N_i^{m+1}=0$. This contradicts case 1 of Lemma~\ref{lem:chain}. Each step advances the scaling character by one. If a sequence of steps visits two distinct characters with unique exponents $u$ and $q-u$, in that order and $s$ steps apart, then $N_i^s$ vanishes on the first of those spaces. Indeed $D_i^s$ there is zero if $u+s>q$, and otherwise $u+s=q-u$ by uniqueness at the destination. In the latter case $D_i^s$ agrees there with a scalar multiple of the reflection. Thus the map does not raise costs, whereas its component of increase $sa>0$ is exactly $N_i^s$. This argument allows many basis vectors of different costs within one character space.

For $Z^m$ a nonzero path of $m+1$ steps would visit $m+2$ distinct exponents, more than the $m+1$ reflection orbits. For the binomial, $\ell\ge m+2$, so such a path would still visit $m+2$ distinct characters. At most $2d+1$ have two exponents, corresponding to smaller exponents $0,\ldots,2d$. The remaining characters have unique exponents $2d+1,\ldots,\ell-1$. These form $m-2d$ reflection orbits, including the fixed point $m$. The path visits at least $m-2d+1$ of them. In both cases a reflected pair must occur. If the pair occurs after $j$ and $j+s$ steps from a character space $E_c$, then $N_i^jE_c\subseteq E_{c+j}$ and $N_i^s|_{E_{c+j}}=0$. This gives $N_i^{m+1}|_{E_c}=0$ as required.
\end{proof}

\section{The lowest-degree form and its two invariant subspaces}\label{sec:graded}

We now work over an algebraically closed field $K$ of characteristic $p\ge5$. Extending scalars suffices for a lower bound. Put $q=p-1$, $m=q/2$, $N=p^n$, and
\[
 R=K[Z_1,\ldots,Z_n]/(Z_1^p,\ldots,Z_n^p),\qquad
 R=R_{\mathrm{ev}}\oplus R_{\mathrm{od}}
\]
according to total degree modulo two. The reduced monomials also give a basis of functions on $\F_p^n$, by interpolation. We identify the two vector spaces, keeping the two multiplication laws distinct. For $n$-tuples $X,Y$ of indeterminates set
\[
               (L_1,L_2,L_3,L_4)=(X,Y,2Y-X,3Y-2X).
\]
The four-term indicator as a multilinear form is
\[
     A(f_1,f_2,f_3,f_4)=\sum_{X,Y\in\F_p^n}\prod_{i=1}^4 f_i(L_i).
\]
Every nonzero entry in monomial bases has total degree at least $2nq$, by summing powers in $\F_p$. In degree $2nq$ the only contribution has exponent $q$ in each of the $2n$ variables. Since $(-1)^{2n}=1$, the form retaining exactly that degree is
\begin{equation}\label{eq:A0}
       A_0(f_1,f_2,f_3,f_4)
       =[X^{q\mathbf1}Y^{q\mathbf1}]\prod_{i=1}^4 f_i(L_i).
\end{equation}
Products here may be taken with all $X_i^p=Y_i^p=0$. Write $B_v=A_0(\cdot,\cdot,\cdot,v)$.

After the change $U=-X,V=2Y$ applied in every coordinate, the four entries become $-U,V/2,U+V,2(U+3V/4)$. Absorbing nonzero factors into the four monomial bases identifies $A_0$ with the grouped product of $n$ copies of \eqref{eq:normalized} with $\lambda=3/4$, up to an overall nonzero scalar. This change preserves degree and parity.

\begin{lem}\label{lem:limit}
Given a partition decomposition of $A$ of length $r$ with $s$ summands isolating the fourth axis, there is a graded subspace $W_0\le R$ of dimension at least $N-s$ on which $\sr(B_v)\le r-s$ for every $v\in W_0$.
\end{lem}
\begin{proof}
Let $W$ be the common kernel of the $s$ fourth-axis factors. Contracting by any vector in $W$ kills those summands, and each other bipartition becomes a slice. This remains true over $K(t)$ for vectors in the scalar extension of $W$.

Choose a basis $h_i$ of $W$ adapted to the increasing filtration by degree, with degrees $d_i$ and independent top parts $u_i$. Take $W_0=\langle u_i\rangle$. Define $D_t Z^\beta=t^{|\beta|} Z^\beta$. For $v=\sum_i c_i u_i$, the form
\[
 t^{-2nq} A\Big(D_t\cdot,D_t\cdot,D_t\cdot,\sum_i c_i t^{d_i}h_i\Big)
\]
has polynomial entries. Its constant term is $B_v$, because using a lower term of $h_i$ gives a strictly positive power of $t$. Over $K(t)$ its slice rank is at most $r-s$.

This last bound survives setting $t=0$. In each of three vanishing spaces over $K(t)$ take a row basis and choose a nonzero maximal minor of least valuation at zero. Reduce its columns to the identity. All other entries are ratios of maximal minors regular at zero. Specialization preserves the three dimensions and the vanishing. The trilinear vanishing criterion proves the assertion. In particular, the argument makes no assumption about closedness of partition rank.
\end{proof}

\begin{lem}\label{lem:group}
There is a finite group of linear transformations of $R$ preserving both parity spaces, acting irreducibly on each, and satisfying $\sr(B_{gv})=\sr(B_v)$.
\end{lem}
\begin{proof}
We give three simultaneous changes on the four axes preserving \eqref{eq:A0} up to a nonzero scalar. Use only parameters in $\F_{p^2}\subset K$, so the group generated on the fourth axis is finite.

\emph{Linear substitutions.} Apply $Z\mapsto gZ$, $g\in\mathrm{GL}_n(\F_{p^2})$, on every axis. This substitutes $gX,gY$ in the truncated ring, where the $p$th powers still vanish and the top degree is one-dimensional.

\emph{Quadratic multipliers.} Write $(\eta_1,\eta_2,\eta_3,\eta_4)=(-1,3,-3,1)$. In any one coordinate multiply the $i$th input by
\[
           \sum_{j=0}^m (c\eta_i Z^2)^j/j!,\qquad c\in\F_{p^2}.
\]
These are units. After substitution their product is one. Indeed $\sum_i\eta_i L_i^2=0$ in this coordinate. For $1\le j<p$ the coefficient of $c^j$ is the $j$th power of this sum divided by $j!$, since $L_i^p=0$. For $j\ge p$ the degree exceeds $2q$.

\emph{Quadratic differentials.} With $\partial$ the derivative in the chosen coordinate, apply on axis $i$ the unitriangular operator
\[
                 \sum_{j=0}^m (c\eta_i^{-1}\partial^2)^j/j!.
\]
Write $\partial_i$ for the derivative on input $i$. The functional $A_0$ kills the image of both
$\partial_1-\partial_3-2\partial_4$ and
$\partial_2+2\partial_3+3\partial_4$ on the fourfold tensor product. By the chain rule these are derivatives in $X$ and $Y$ after substitution, and a derivative in the truncated ring has zero top coefficient. The derivatives are well-defined since the characteristic is $p$. The polynomial $\sum_i\eta_i^{-1}\partial_i^2$ belongs to the ideal of the two displayed linear forms, as substitution of $\partial_1=\partial_3+2\partial_4$ and $\partial_2=-2\partial_3-3\partial_4$ shows. Thus the positive powers of $c$ below $p$ contribute zero by the same exponential expansion. Powers $c^j$ with $j\ge p$ lower the degree in this coordinate from at most $4q$ to below $2q$.

All generators preserve parity. Diagonal substitutions distinguish all reduced monomials since $p^2-1>q$. Thus an invariant space contains each monomial appearing in its vectors, by interpolation. The linear coefficient of a shear $Z_i\mapsto Z_i+cZ_j$ moves one unit of exponent from $i$ to $j$ whenever the source is positive and the target is below $q$. Taking the coefficient of $c$ in the last two families on the fourth axis permits raising or lowering any exponent by two whenever admissible. All coefficients used are nonzero and can be extracted by interpolation, since the degrees in $c$ are at most $q$. These moves connect each parity class. Reduce exponents to zero or one, then combine any two ones and remove two, reversing the moves as needed. This proves irreducibility. Since the other three changes are invertible, the slice rank of the contraction is unchanged.
\end{proof}

\begin{prop}\label{prop:target}
Except when $(p,n)=(5,1)$, each of $R_{\mathrm{ev}}$ and $R_{\mathrm{od}}$ contains a vector $v$ for which $B_v$ is semistable.
\end{prop}

\begin{proof}
If $p\ge7$, take the product of $n$ even choices from Proposition~\ref{prop:local}, then replace the first by an odd choice for the other parity. Starting with a nonzero scalar and appending factors gives semistability in each case. In characteristic five the even choice is still available. The odd choice for $n\ge2$ is constructed in Section~\ref{sec:five} using two coordinates and then appending even ones by Proposition~\ref{prop:local}.
\end{proof}

Here is how the proposition finishes the modular argument. Of the two parity spaces take $V$ with
\[
                \frac{\dim(W_0\cap V)}{\dim V}
                    \ge\frac{\dim W_0}{N},
\]
which exists since $W_0$ is graded. By Theorem~\ref{thm:family} and Lemmas~\ref{lem:limit} and~\ref{lem:group},
\[
               r-s\ \ge\ \max_{v\in W_0\cap V}\sr(B_v)
                  \ \ge\ \dim W_0\ \ge\ N-s.
\]
Hence $r\ge N$. For $(p,n)=(5,1)$ apply Theorem~\ref{thm:box} directly. This proves Theorem~\ref{thm:main}, subject to the two-coordinate construction.

\section{The remaining contraction in characteristic five}\label{sec:five}

For a single digit in characteristic five the odd subspace has no semistable contraction. Up to a scalar, an odd polynomial with nonzero linear term is $Z+cZ^3$, equivalent to $Z$ by the quadratic multiplier in Lemma~\ref{lem:group}. Its polynomial identity holds for every $c\in K$, though the lemma takes only finitely many $c$ for its group. For $Z$ and $Z^3$ the total degrees in \eqref{eq:loc} differ from the mean $6$ required by uniform marginals. This explains why the next construction uses two digits.

For the progression problem both parameters in \eqref{eq:normalized} are $2$. We give a certificate valid also for two possibly equal parameters $x,y\in K\setminus\{0,1\}$, for use in Section~\ref{sec:oa}. Denote the one-coordinate coefficient by
\[
 F_t(a,b,c,d)=\ind_{a+b+c+d=8}[u^{4-b}](1+u)^c(1+tu)^d,
 \qquad F=F_2 .
\]
We may simultaneously replace each parameter $t$ by $1-t$ or $1/t$. The substitutions $(X',Y')=(X+Y,-Y)$ and $(tY,tX)$ respectively preserve the fourth linear form after the parameter change. They permute the first three forms up to nonzero factors, with the same permutation across coordinates. Thus assume $x\ne-1$, using $1-x$ if necessary.

\begin{lem}\label{lem:oe}
For the grouped product $T_x\boxtimes T_y$ the contraction by
$h(Z_1,Z_2)=Z_1+Z_1^3Z_2^4$ is semistable.
\end{lem}
\begin{proof}
Label $Z_1^aZ_2^b$ by $a+5b$. Simultaneously scale these basis vectors on all three remaining axes by $\epsilon^a t^{b-2a}$, where $\epsilon=\pm1$ and $t\in K^\times$. The two exponent sums are $(7,8)$ or $(5,4)$, so the form is multiplied by $\epsilon t^{-6}$. Equal characters require an even difference of first exponents and twice that difference in the second exponents. Thus the joint character spaces are the three planes with pairs $(i,i+22)$ for $i=0,1,2$, and the singleton labels $3,\ldots,21$.

The certificate below consists of fourteen singleton triples and eighteen pairs of triples. A plane is indicated by its lower label. Each triple has mass $1/2$, counting repetitions. Each singleton occurs twice per axis, and each plane occurs four times in two pairs.

{\setlength{\arraycolsep}{3pt}
\[
\begin{array}{@{}ccccccc@{}}
(3,15,7)&(4,16,5)&(5,3,17)&(5,4,16)&(8,5,12)&(9,10,6)&(10,7,8)\\
(14,18,15)&(15,14,18)&(17,9,21)&(18,15,14)&(19,8,20)&(20,19,8)&(21,17,9)
\end{array}
\]
\[
\begin{array}{cc@{\qquad\qquad}cc}
\text{Pair of triples}&cuvw&\text{Pair of triples}&cuvw\\ \hline
(0,11,14)\;(0,12,13)&3130&(0,6,19)\;(0,8,17)&1121\\
(1,20,4)\;(1,21,3)&3130&(1,20,4)\;(1,21,3)&3130\\
(2,10,13)\;(2,11,12)&2310&(2,17,6)\;(2,18,5)&3300\\
(6,0,19)\;(7,0,18)&2030&(16,0,9)\;(18,0,7)&1021\\
(3,1,21)\;(4,1,20)&2300&(13,1,11)\;(14,1,10)&2300\\
(7,2,16)\;(8,2,15)&3100&(12,2,11)\;(13,2,10)&3100\\
(11,14,0)\;(12,13,0)&3010&(6,19,0)\;(9,16,0)&4111\\
(20,4,1)\;(21,3,1)&3010&(15,9,1)\;(19,5,1)&4111\\
(10,13,2)\;(11,12,2)&2030&(16,7,2)\;(17,6,2)&1031
\end{array}
\]}
For a triple let $\mathbf a,\mathbf b$ be the three low and three high base-five digits. For the singletons the two coefficient factors are $F_x(\mathbf a,3)F_y(\mathbf b,4)$ or $F_x(\mathbf a,1)F_y(\mathbf b,0)$ according as $\sum a_i=5$ or $7$. These are nonzero. Each quadruple of exponents sums to eight and has a zero or a four. In the first case normalize the three remaining linear forms and use a nonzero binomial coefficient. In the second take the form raised to the fourth power as one variable, leaving only the complementary variable in the other factors.

In each pair the two triples have the same high digits and the same plane, say on axis $i$. The functional on the plane has coordinates
\[
    \big(F_x(\mathbf a,3)F_y(\mathbf b,4),\
          F_x(\mathbf a+2e_i,1)F_y(\mathbf b+4e_i,0)\big).
\]
Remove the nonzero high-digit factors from the two columns. By the displayed rule for $F_t$, the determinant of the two rows is $c x^u(x-1)^v(x+1)^w$, with the four digits in the table. It is nonzero. In any basis of that plane, a nonzero determinant term assigns distinct coordinates to these two triples. Therefore the masses give a fractional perfect matching in every adapted basis. Apply Lemma~\ref{lem:flag}.
\end{proof}

Taking $x=y=2$ proves the remaining case of Proposition~\ref{prop:target}, and hence completes the proof of Theorem~\ref{thm:main}.

\section{Groups of odd order and carries}\label{sec:groups}

The lowest-degree argument can be used even when the underlying group has elements of order $p^j$ with $j>1$.

To prove Theorem~\ref{thm:odd}, by Proposition~\ref{prop:coprime} we need only consider $\operatorname{char}K=p\ge5$ dividing $|G|$. Extend scalars to an algebraic closure and write $G=P\times H$, with $P$ the Sylow $p$-subgroup, $|P|=p^n$, and $p\nmid |H|$. Write $A_H$ for the indicator on $H$.

\subsection{The digit filtration}

Identify $P$ as a set with $\F_p^n$ by writing each of its cyclic factors in base $p$. Order the digits so that less significant digits of the same factor occur earlier. Give digit $j$ weight $D^{j-1}$ for an integer $D>4q+1$. Use reduced monomial functions on the digits, tensored with an arbitrary basis on $H$.

In the parametrization by the first two entries $X,Y$, the $j$th digit of any of the four entries is its linear form $L_i(X_j,Y_j)$ plus a function of earlier digits. This follows by reduction modulo the successive powers of $p$ in the cyclic factor and includes negative coefficients. Sum over $X_j,Y_j$ starting at the last digit. As long as the four exponents sum to $2q$ at the current digit, every term using a carry has degree less than $2q$ in $X_j,Y_j$ and vanishes. The remaining multiplier is the local coefficient from \eqref{eq:A0}, independent of earlier digits. At the first digit from the top where the sum differs from $2q$, a deficit makes the whole entry zero, and an excess already forces a larger weighted degree. Thus the lowest degree and its form are
\[
          2q\sum_{j=1}^n D^{j-1},
                  \qquad A_0\boxtimes A_H .
\]
Indeed an excess at the last differing digit outweighs all possible deficits at earlier digits. With these weights the proof of Lemma~\ref{lem:limit} applies verbatim, replacing ordinary degree by weighted degree and keeping the $H$-labels in degree zero. In particular the resulting fourth-axis space splits by parity of the \emph{ordinary} digit degree, since equal weighted degrees of reduced monomials force equal exponent vectors.

On the fourth $H$-space the translations and multiplication by characters preserve contraction ranks. Translations act simultaneously on all four axes. A character at the last entry factors through the preceding two since $x_3=2x_2-x_1$. These transformations generate a finite group, consisting of translations times characters and roots of unity of bounded order. Their action is irreducible because characters separate points and translations are transitive. Here we use that $K$ contains all roots of unity of order dividing $|H|$, and $p\nmid |H|$.

The product with the group of Lemma~\ref{lem:group} acts irreducibly on each space $R_{\mathrm{ev}}\otimes K^H$ and $R_{\mathrm{od}}\otimes K^H$. Indeed the diagonal operations separate the joint labels, and the monomial moves and translations connect the labels of a given parity. Thus the same dimension argument applies as soon as we exhibit semistable contractions in both spaces.

Contracting $A_H$ by the constant one gives the three-term progression indicator. In character bases it is a nonzero diagonal form up to relabelling, since the surviving triples are $(w,-2w,w)$ in additive notation on the character group and $|H|$ is odd. Its grouped tensor product with a semistable form is a direct sum of copies of that form. Proposition~\ref{prop:target} now suffices unless $p^n=5$. In that case the even contraction still works. We may suppose $|H|>1$, since $G=\F_5$ was already handled.

\subsection{One base-five digit and a nontrivial coprime factor}

Write $\widehat H$ additively, and let $e_u$ denote the character indexed by $u$. Fix $0\ne\delta\in\widehat H$. In the normalized one-coordinate model of Section~\ref{sec:local} take the odd contraction
\[
                   Z\otimes e_0+Z^3\otimes e_\delta .
\]
Index the three remaining bases by $(a,u),(b,v),(c,w)$, consisting of a digit exponent and a character. For the contribution with last exponent $1+2j$, $j=0,1$, the support requires
\begin{equation}\label{eq:mix}
         a+b+c=7-2j,\qquad u=w+2j\delta,\qquad v=-2w-3j\delta.
\end{equation}
The coefficient is $|H|^2 F(a,b,c,1+2j)$, with $F$ from Section~\ref{sec:five}. These assertions follow by summing over the initial value and the common difference in $H$.

For $g,k\in H$ and $t^2=e_\delta(g)^{-1}$ scale the three inputs by
\[
       t^a e_u(g+3k),\qquad t^b e_v(g+2k),\qquad t^c e_w(g+k).
\]
The product on \eqref{eq:mix} is $t^7$. In a joint character space two labels on the first axis must have even exponent difference $a-a'=2s$ since both signs of $t$ occur. Varying $g,k$ then requires $u-u'=s\delta$ and $3s\delta=0$. The analogous conditions on the next two axes replace $3$ by $2$ and $1$, respectively. Thus those axes split into lines, since $|s|\le2$ and $\delta$ has odd order at least three. On the first axis all spaces are lines unless $\delta$ has order three. In that case the blocks are indexed by the parity of $a$ and by $u+a\delta$.

Use the following pairs $(b,c)$, each with mass $1/2$ for every $w$. Each digit occurs twice in each projection of the full list. For a pair put
$V_a=\sum_{j=0}^1 F(a,b,c,1+2j)$.
The table lists the functional coordinates, in order $a=0,2,4$ in the first two rows and $a=1,3$ in the last two. Each row is a square list of vectors.
\[
\begin{array}{c|l|l|c}
  & (b,c)&(V_a)_a&\det\bmod 5\\ \hline
 1&(0,1),(2,3),(3,4)&(0,0,3),(3,4,0),(1,0,0)&3\\
 2&(1,0),(3,4),(4,1)&(0,0,3),(1,0,0),(1,1,0)&3\\
 3&(4,2),(0,2)&(1,0),(0,3)&3\\
 4&(1,3),(2,0)&(3,2),(0,2)&1
\end{array}
\]

If $\delta$ has order three, then $v=-2w$ and $u+a\delta=w+(7-b-c)\delta$. For each pair, varying $w$ visits each first-axis block of the required parity once. Within each block, each of its two rows in the table is a basis of functionals, up to the common multiplier $|H|^2$. In any basis of the block assign these functionals bijectively to its coordinates by a nonzero determinant term, separately for the two rows. Each coordinate receives two half-units. The other vertices also receive two half-units because $w\mapsto-2w$ is a bijection.

Otherwise all blocks are lines. Use a nonzero determinant term of each row to select a digit $a$ per pair in that row, independently of $w$. Each selected coefficient determines $j$ uniquely. Both maps from $w$ to $u,v$ in \eqref{eq:mix} are bijections for that choice. Every label on every axis again receives total mass one. Lemma~\ref{lem:flag} now proves semistability. This supplies the remaining odd contraction and finishes Theorem~\ref{thm:odd}.

\begin{rem}
The exception in characteristic three is necessary in general. For $G=\F_3^2$ the fourth variable repeats the first. The three-term indicator is $\prod_{i=1}^2(1-(x_i+y_i+z_i)^2)$. The total degree is at most four, so each monomial is constant in $x$ or has degree at most one in $y$ or $z$. Grouping by these monomials on one axis gives at most $1+3+3=7$ slices. Attach the equality of the first and fourth variables to the side containing the first variable in each term. This gives partition rank at most seven, below nine.
\end{rem}

\section{Contraction spaces and fractional matching}\label{sec:strong}

In this section we work over an algebraically closed field of characteristic $p\ge5$. We strengthen the interpolation argument to use it both on a group and on a quotient.

Recall $\sigma(B)$ from Section~\ref{sec:box}. By linear programming duality $\sigma(B)$ is the least total cost of nonnegative vertex costs in any product basis with cost sum at least one on each support triple. This is the support description of stable rank \cite[Corollary~4.2 and Theorem~4.4]{Der}. We have $\sigma(B)\le\sr(B)$ by the vanishing criterion. Semistability in format $N\times N\times N$ means exactly $\sigma(B)=N$.

Following the optimal-flag principle in \cite[Section~6]{Gr}, in minimizing the total cost, choose among the minimizers one with least sum of squared costs. The common-basis argument of Lemma~\ref{lem:flag} shows that the resulting weighted flags are unique. In particular symmetries preserve them. For a diagonal group of symmetries we may compute $\sigma$ by minimizing just in bases refining the character spaces.

\begin{lem}\label{lem:frob}
For a trilinear polynomial family $B(T)$ of degree $d$ with leading form $B_*$ and any $b$ distinct points $z_j$,
\[
                  \sum_j\sigma(B(z_j))\ge (b-d)\sigma(B_*).
\]
In particular $\sigma(B(0))\le\max_{t\ne0}\sigma(B(t))$.
\end{lem}
\begin{proof}
At each $z_j$ choose three bases and optimal fractional covering costs $c_{ijl}$ for basis label $l$ on axis $i$. Let $Q=p^e$ and take $\zeta_j^Q=z_j$. Impose on each test polynomial on axis $i$ the condition that its coordinate $l$ in the corresponding basis vanish at $\zeta_j$ to order at least $\lceil Q c_{ijl}\rceil$.

As in Lemma~\ref{lem:roots}, we can choose a full list on each axis with independent leading vectors and degree sum at most the total number of scalar conditions. To see this for multiplicities, increase one required order from $a$ to $a+1$ at a time. The new condition is the vanishing of a scalar Taylor coefficient of order $a$. If needed, use a column of least degree with nonzero coefficient to clear it from all other columns, then multiply that column by $T-\zeta_j$. This preserves previous divisibilities and leading independence and raises the degree sum by one. Ordinary polynomial coefficients in $T-\zeta_j$ are used throughout.

Now $B(T^Q)$ is congruent to $B(z_j)$ modulo $(T-\zeta_j)^Q$. Upon inserting the test polynomials every evaluation vanishes to order at least $Q$ at $\zeta_j$, by the covering conditions. On each support triple of $B_*$ in the leading bases, the sum of the three test degrees is therefore at least $Q(b-d)$. Sum against a matching of mass $\sigma(B_*)$. Nonnegative degrees and vertex capacities give
\[
             Q(b-d)\sigma(B_*)\le\sum_{i,j,l}\lceil Qc_{ijl}\rceil .
\]
Divide by $Q$ and let $e\to\infty$. For the last assertion apply the inequality to $T^dB(1/T)$ at arbitrarily many nonzero points, treating a zero constant term separately.
\end{proof}

\begin{lem}\label{lem:relative}
Let a finite group $\Gamma$ act on a finite-dimensional space $V$ and preserve $\sigma(B_v)$ for a linear family $v\mapsto B_v$. Suppose $W\le V$, $0<\alpha\le1$, and
\[
      \dim(D\cap W^\perp)\le(1-\alpha)\dim D
              \quad\text{for every invariant }D\le V^* .
\]
Then $\max_{w\in W}\sigma(B_w)\ge\alpha\max_{v\in V}\sigma(B_v)$.
\end{lem}
\begin{proof}
There are only finitely many possible $\sigma$ values in a fixed format. We may assume the maximum on $V$ is positive, so $V\ne0$ and the hypothesis with $D=V^*$ gives $W\ne0$. Inequality~\eqref{eq:average} follows exactly as before. Its largest maximizing space is invariant and hence gives a nonpositive difference by hypothesis. This is the only group input in Lemma~\ref{lem:interp}. Taking $\lambda$ of maximal $\sigma$ in the proof of Theorem~\ref{thm:family} and replacing Lemma~\ref{lem:roots} by Lemma~\ref{lem:frob} gives the claim.
\end{proof}

\begin{cor}\label{cor:allW}
For the full indicator on $G=\F_p^n$ and any subspace $E\le K^G$,
\[
              \max_{v\in E}\sigma\big(A(\cdot,\cdot,\cdot,v)\big)
                       \ge \dim E .
\]
\end{cor}
\begin{proof}
Apply the degree filtration of Lemma~\ref{lem:limit} to $E$. Every contraction in the graded subspace is a constant term of the displayed degeneration there, with all nonzero parameter values equivalent up to scalar and basis changes to contractions by vectors of $E$. Writing $E_0$ for this graded subspace, Lemma~\ref{lem:frob} gives
\[
  \max_{v\in E_0}\sigma(B_v)\le
  \max_{u\in E}\sigma\big(A(\cdot,\cdot,\cdot,u)\big).
\]
The generators in Lemma~\ref{lem:group} act by basis changes on the other axes and nonzero scalars, hence preserve $\sigma$ as well. Choose the denser parity as in Section~\ref{sec:graded} and apply Lemma~\ref{lem:relative} with $\alpha$ that density, using Proposition~\ref{prop:target}. The zero space and the trivial group are immediate.

For $p=5,n=1$ and $\dim E=5$, fix one fourth label to get a diagonal form up to permutations. Otherwise take a nonzero homogeneous vector of the graded space, a multiple of $Z^d$. Simultaneous scaling on the other axes separates the labels and preserves $C_{Z^d}$ up to scalar. Thus the minimum defining $\sigma$ is attained in the monomial bases. For $d=0,4$ there are $15$ edges of maximum vertex degree $5$. For $d=1,3$ there are $16$ edges of maximum degree $4$, and for $d=2$ there are $17$ edges of maximum degree $5$, all by \eqref{eq:loc}. Uniform weights give mass at least three in every case. If $\dim E=4$, the graded space contains an odd monomial, giving mass at least four.
\end{proof}

\section{Linear orthogonal arrays}\label{sec:oa}

An index-one orthogonal array of strength two with four columns is a set of quadruples in which every ordered pair of symbols occurs exactly once in every two chosen columns. Four-term progressions give an example when multiplication by two and by three are bijections. The next result allows the linear rule to vary across coordinates and involves no common difference.

\begin{thm}\label{thm:oa}
Let $K$ be a field, let $G$ be a finite abelian group, and let $L$ and $I-L$ be automorphisms of $G$. The indicator of
\[
                  (x,y,x+y,x+Ly),\qquad x,y\in G,
\]
has partition rank $|G|$ over $K$ if $|G|$ is invertible in $K$ or if $\operatorname{char}K\ge5$.
\end{thm}

In particular this covers every linear subspace of $(\F_p^n)^4$ projecting bijectively onto every pair of coordinates for $p\ge5$. Indeed, parametrize by the first two coordinates. The linear coefficients of both inputs in the third and fourth coordinates are invertible. Relabel the first two inputs to make the third their sum, then relabel the fourth to make the coefficient of the first input the identity. The remaining pair projection gives invertibility of $I-L$.

We use a simple variant of Theorem~\ref{thm:family}. Instead of irreducibility, suppose every nonzero invariant subspace contains a parameter giving a semistable form. Then the same conclusion holds. For nonzero $W$ choose a nonzero invariant $V_0\le V$ maximizing
$\alpha=\dim(W\cap V_0)/\dim V_0$, and put $W_0=W\cap V_0$. For every invariant $D\le V_0^*$,
\[
      \dim(D\cap W_0^\perp)
        =\dim D-\dim W_0+\dim(W_0\cap D^\perp)
        \le (1-\alpha)\dim D.
\]
By the largest-maximizer argument this is enough for \eqref{eq:average} on $V_0$. Now use the proof of Theorem~\ref{thm:family} with this $\alpha$, which is at least the original density.

\begin{proof}[Proof of Theorem~\ref{thm:oa}]
Work over an algebraic closure. If $|G|$ is invertible, contract the last input by a nonzero vector killing the factors that isolate it, assuming fewer than $|G|$ partition terms. The support lies in $x+y-z=0$ and contains a perfect matching, obtained by fixing the last label where the vector is nonzero. Simultaneous character multipliers with signs $+,+,-$ preserve the form and distinguish the labels. Lemma~\ref{lem:flag} gives a contradiction.

Now suppose the characteristic $p\ge5$ divides $|G|$. Write $G=P\oplus H$ as in Section~\ref{sec:groups}, with $|P|=p^n$. If $|G|=5$, apply the proof of Theorem~\ref{thm:box} directly to the original four pairwise independent forms. Henceforth suppose $|G|>5$. Both factors are preserved by $L$. Put $P_j=p^jP/p^{j+1}P$. Choose linear coordinates on these elementary abelian groups and use representatives of the layers to encode an element of $P$ by successively subtracting its representative in each layer. In layer $j$ the output of $L$ has the form $L_j y_j$ plus a function of the previous layers. Here $L_j$ is the induced linear map on $P_j$. Indeed differences in $p^jP$ map modulo $p^{j+1}P$ by $L_j$. Both $L_j$ and $I-L_j$ are invertible. The same triangular description applies to addition.

Start with $r$ partition terms, $s$ isolating the fourth input. There is a fourth-axis subspace of dimension at least $|G|-s$ on which all contractions have $\sigma\le r-s$. This property passes through the following two specializations. In general, suppose $T(t)$ has polynomial entries and is obtained for $t\ne0$ by invertible rational changes on the axes and a nonzero scalar. Transport the parameter subspace by the inverse fourth change. Over $K(t)$ normalize a row basis at a minor of least valuation as in Lemma~\ref{lem:limit}. It specializes with the same dimension. Each vector in the specialized subspace lifts to a regular rational combination of the rows. Its contraction has stable rank at most $r-s$ at all but finitely many nonzero $t$. Clear denominators by a polynomial nonzero at zero and apply Lemma~\ref{lem:frob} at arbitrarily many such points to transfer that bound to $t=0$.

First apply the digit argument of Section~\ref{sec:groups}, giving all digits in layer $j$ weight $D^j$ with $D>4nq+1$ an integer. At the last layer where the exponent sum differs from $2q\dim P_j$, a deficit gives zero and an excess raises the weighted degree. At equality the carries drop out because each use of a lower-layer term lowers the current layer's degree. Thus the lowest part is a grouped product over the layers of the corresponding truncated top-coefficient forms, together with the unchanged indicator on $H$.

On each layer a simultaneous linear substitution changes $L_j$ by similarity, up to a nonzero top coefficient factor. Triangularize $L_j$ over the algebraic closure. If the layer has dimension $a$, conjugate this upper triangular matrix by $S=\operatorname{diag}(t,t^2,\ldots,t^a)$, replacing it by $S^{-1}L_j S$. Its entries are polynomial and the off-diagonal ones vanish at zero. This second specialization gives the product of local forms $T_{\lambda_i}$ in \eqref{eq:normalized} for the eigenvalues $\lambda_i\ne0,1$, together with the $H$-factor.

In each local coordinate the simultaneous scalings, the quadratic multipliers with $\eta$ from Section~\ref{sec:local}, and the reflection generate an action on the parameter space preserving the stable ranks of contractions. For the multipliers use $\sum_i\eta_i L_i^2=0$ exactly as in Lemma~\ref{lem:group}. Use parameters in a finite subfield containing the eigenvalues and $\F_{p^2}$, with $b=1$ in the reflection. These changes distinguish the monomials and connect exponents of each parity by steps of two. On $H$ take translations and character multipliers. Fourth characters split between the first two inputs, and translating $x$ translates the last input as required. These actions preserve contraction ranks by invertible changes on the other three axes.

Every nonzero invariant subspace for the resulting finite group contains the span of all monomials of some fixed list of coordinate parities, tensored with the full $H$-space. Indeed extract one joint monomial and point label by diagonal operators, then apply the moves and translations. The constant contraction on $H$ gives the three-variable addition tensor, diagonal in character bases up to relabelling and a scalar. For $p\ge7$, starting with this diagonal form, append one witness for each chosen parity by Proposition~\ref{prop:local}. For $p=5$ and $n\ge2$, Proposition~\ref{prop:allfive} in the appendix gives the witnesses for all digit parities, and the diagonal factor just takes their direct sum. For $p=5,n=1$ we supply the remaining argument immediately below. This gives a semistable contraction in every nonzero invariant subspace. The variant proved above, using Lemma~\ref{lem:relative} for stable rank, gives $r-s\ge |G|-s$.
\end{proof}

\subsection{A single five-element layer}\label{sec:mixedOA}

To finish the characteristic-five case not covered by the preceding product argument, let $|P|=5$. On this layer we can take $\lambda=2$ by Section~\ref{sec:five}, since the permitted substitutions act transitively on $2,3,4$. Apply the same permutation to the first three inputs on $H$ and normalize their linear forms again. The resulting rule there is still $(x,y,x+y,x+Ly)$ for some $L$ with $L,I-L$ invertible. Since $H$ is nontrivial take $0\ne\delta\in\widehat H$.

The even parameter is $Z^2\otimes e_0$. In the odd space take $Z\otimes e_0+Z^3\otimes e_\delta$. With labels $(a,u),(b,v),(c,w)$ as in Section~\ref{sec:groups}, the term of fourth exponent $1+2j$, $j=0,1$, requires
\[
           a+b+c=7-2j,\quad u=-w-j\delta,\quad
                           v=-w-jL^*\delta .
\]
The coefficient is $|H|^2F(a,b,c,1+2j)$. Here $L^*$ is the character action by precomposition. For $g,k\in H$ choose either root of $t^2=e_\delta(g+Lk)^{-1}$. The multipliers $t^ae_u(g),t^be_v(k),t^ce_w(g+k)$ preserve the form up to a scalar. On the first axis equal characters require $a-a'=2s$, $u-u'=s\delta$, $sL^*\delta=0$. The other two axes give the same restriction $s\delta=0$ using invertibility of $L$ and $I-L$. Therefore the character spaces are lines, except that for $\delta$ of order two the labels $0,4$ with the same character form a plane.

For each $w$, use all permutations of $(0,3,4),(0,1,4)$ with mass $1/8$, all permutations of $(1,2,4),(0,2,3)$ with mass $1/4$, and the two ordered triples $(3,1,3),(1,3,1)$ with mass $1/4$. The formula for $F$ shows all are nonzero. Every digit has mass one in each position, and $u,v$ each range bijectively as $w$ varies for a given triple.

When the planes occur, the two triples obtained by interchanging $0,4$ have the same character labels and form an invertible off-diagonal matrix. In the new plane bases use any nonzero determinant term with the same mass per entry. Among the triples with just one endpoint digit, the total masses demanding $0$ and $4$ are equal at each plane, and each corresponding functional uses only its indicated digit. A single nonzero determinant term of the basis change assigns the two demands to distinct new coordinates. These assertions use that the three character indices determine $j$, so different summands cannot cancel in the indicated blocks. This gives the desired matching in arbitrary adapted bases. Lemma~\ref{lem:flag} finishes the exceptional case.

\section{Arbitrary weights on the common difference}\label{sec:diff}

Let $G=\F_p^n$, $N=p^n$, and let $0\ne w:G\to K$. On the four-term relation put
\[
            T_w(x,x+d,x+2d,x+3d)=w(d)
\]
and take zero elsewhere. The diagonal may vanish, and the set of allowed differences may be as small as a singleton.

\begin{thm}\label{thm:diff}
Let $\operatorname{char}K=p\ge5$. If $l$ is the remainder of the reduced polynomial degree of $w$ modulo $p-1$, then
\[
       \prk_K(T_w)\ \ge\ \left\lceil\frac{N}{l+2}\right\rceil
                       \ \ge\ \frac{N}{p}.
\]
In particular the minimum over nonzero difference weights has exponential rate $p$ for fixed $p$.
\end{thm}

We may pass to an algebraic closure. Throughout the proofs and auxiliary lemmas of this section we work over an algebraically closed field of characteristic $p\ge5$. We first show how to lift a fractional matching bound from a quotient. For $G=H\oplus B$, index each axis by $H\times B$. For a trilinear form $C$ invariant under simultaneous translation by $H$, define
\[
      \bar C(x,y,z)=\sum_{s,t\in H} C((0,x),(s,y),(t,z)).
\]
Here we write the same letter for a form and its entries in point-mass bases.

\begin{lem}\label{lem:lift}
With this notation, $\sigma(C)\ge |H|\sigma(\bar C)$.
\end{lem}
\begin{proof}
It suffices to treat $H=\F_p$ and iterate. Contracting successive subgroups by the displayed rule gives the same sum, with the remaining translations still acting. Write $q=p-1$. On each test space let $g$ translate the first label by one and put $J=g-1$. Then $J^p=0$ and $J^q=\sum_{j=0}^{p-1}g^j$. Embed $K^B$ at the label zero by $x\mapsto\tilde x$. Every vector has a unique expansion $\sum_{a=0}^q J^a\tilde x_a$, by the triangular binomial change of basis.

Take minimizing cost flags as above. Each subspace $E$ of each flag is $J$-invariant. At level $a$ on that axis use the induced subspace
\[
       E[a]=\{x_a:\ \sum_{i=a}^q J^i\tilde x_i\in E\}
                   \ \subseteq K^B .
\]
The dimensions of the $E[a]$ sum to $\dim E$ by successive projection, and $E[a]\subseteq E[a+1]$ by multiplication by $J$ for $a<q$. Use the original cost thresholds on these flags. Denote by $c_{i,a}$ the sum of the resulting basis costs for axis $i$ at level $a$. Thus $\sum_{i,a}c_{i,a}=\sigma(C)$ and $c_{i,q}\le c_{i,a}$.

For $0\le a\le q$ use the three levels $(a,q-a,q)$. Lift adapted basis vectors at those levels inside the corresponding original cost subspaces. The value on these lifts is
\[
                         (-1)^a\bar C(x,y,z).
\]
Indeed the third lift is $J^q\tilde z$, invariant by $g$. Moving $J$ from the first axis to the second thus replaces it by $g^{-1}-1=-g^{-1}J$. Terms of combined order greater than $q$ vanish, and $g^{-a}J^q=J^q$. The remaining value is $(-1)^a C(\tilde x,J^q\tilde y,J^q\tilde z)$, as claimed. Each nonzero triple of the quotient therefore has cost at least one in these bases. Hence
\[
       c_{1,a}+c_{2,q-a}+c_{3,q}\ge\sigma(\bar C).
\]
Sum over $a$ and use $p c_{3,q}\le\sum_a c_{3,a}$.
\end{proof}

\begin{lem}\label{lem:pass}
Let $W\le K^G$ have codimension at most $s$, and let $v\mapsto C_v$ be a linear family with $\sigma(C_v)$ invariant under translation of $v$ by $H$. Write $\pi:G\to B$ for the quotient. For every $0<\delta<1$ there is a subspace $L\le K^B$ of dimension at least $|B|-s/(\delta |H|)$ satisfying
\[
       \max_{v\in W}\sigma(C_v)\ge (1-\delta)
                    \max_{u\in L}\sigma(C_{\pi^*u}).
\]
\end{lem}
\begin{proof}
Write $V=K^G$. Among $H$-invariant subspaces $D\le V^*$ maximize
$\dim(D\cap W^\perp)-\delta\dim D$. Its value is nonnegative, hence $\dim D\le s/\delta$. Put $V'=D^\perp$ and $W'=V'\cap W$. On $V'^*=V^*/D$ the annihilator of $W'$ is $(W^\perp+D)/D$. Every invariant subspace of the quotient is $D'/D$ for an invariant $D'\supseteq D$, so its intersection with this annihilator has dimension
\[
          \dim(D'\cap W^\perp)-\dim(D\cap W^\perp)
                        \le\delta\dim(D'/D).
\]
Apply Lemma~\ref{lem:relative} on $V'$ with $\alpha=1-\delta$. Restrict the maximum on the right to $(V')^H=\pi^*L$. Each of the commuting generators $g$ of an elementary abelian basis retains at least $1/p$ of the dimension upon passing to fixed vectors, since $(g-1)^p=0$. Thus
$\dim L\ge\dim V'/|H|\ge |B|-s/(\delta |H|)$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diff}]
First choose a subspace $H$ so that the function
\[
                   \bar w(\pi d)=\sum_{a\in H}w(d+a)
\]
is nonzero of degree $l$ on $B=G/H$. To do so, a nonzero reduced polynomial $f$ of degree $D\ge q=p-1$ admits a direction $a$ for which $\sum_{t\in\F_p}f(x+ta)$ has degree exactly $D-q$. The degree is at most this by summing powers of $t$. For a top monomial $f_\beta x^\beta$ choose $\gamma\le\beta$ with $|\gamma|=q$. The coefficient of $x^{\beta-\gamma}a^\gamma$ in the sum is $-f_\beta\binom{\beta}{\gamma}\ne0$. The polynomial is reduced separately in $x,a$, so some $a$ works. It is nonzero and the sum descends to the quotient by its span with the same degree. Indeed linear substitutions followed by reduction cannot raise degree, and one can use a linear section in the reverse direction. Iterate until the degree is $l$.

Choose a direction on which the top homogeneous part of $\bar w$ is nonzero, and lift it to $a\in G$. Take $a=0$ if $l=0$. The function
\[
             w'(d)=\sum_{j=0}^l (-1)^{l-j}\binom lj w(d+ja)
\]
has nonzero constant sum on each $H$-coset, by the $l$th finite difference and $l<p$. Normalize that constant to one.

Take a decomposition of $T_w$ with $r$ terms, $s$ of which isolate the fourth axis. On the common kernel $W$ of their fourth factors all contractions have slice rank at most $r-s$. Write $C_v=T_{w'}(\cdot,\cdot,\cdot,v)$. Changing $d$ to $d+ja$ while keeping the last entry fixed translates the first three entries by $-3ja,-2ja,-ja$. Thus on the \emph{same} $W$,
\[
               \sigma(C_v)\le\sr(C_v)\le(l+1)(r-s).
\]
Its stable rank is invariant under translation of $v$ by simultaneous translation of the other labels.

For $u\in K^B$, the form $C_{\pi^*u}$ is invariant under simultaneous $H$-translations. Its quotient as in Lemma~\ref{lem:lift} is the contraction by $u$ of the full indicator on $B$. Indeed, fixing the first $H$-label at zero, the extensions of any quotient progression are indexed by the differences in its coset, whose weights sum to one. Applying Lemmas~\ref{lem:pass} and~\ref{lem:lift}, then Corollary~\ref{cor:allW}, gives
\[
            (l+1)(r-s)\ \ge\ (1-\delta)|H|\dim L
                 \ \ge\ (1-\delta)(N-s/\delta).
\]
Choosing $\delta=1/(l+2)$ cancels the terms involving $s$ and gives the asserted bound.
\end{proof}

\subsection{An absolute constant}\label{sec:absolute}

We now prove Theorem~\ref{thm:rate} with a bound independent of $p$. Keep the quotient from the preceding proof and use the low degree of its weight in one distinguished coordinate. We will retain the information for every parameter $\delta$ in Lemma~\ref{lem:pass}.

\begin{lem}\label{lem:coordinate}
Let $B=\F_p^b$, $M=|B|$, and let $f$ be nonzero of reduced degree $l\le p-2$. For each $L\le K^B$ there are numbers $0\le e_\alpha\le1$, $0\le\alpha\le q=p-1$, with average $\codim L/M$, such that
\[
 \frac1M\max_{u\in L}\sigma(T_f(\cdot,\cdot,\cdot,u))
       \ \ge\ Y_\alpha(1-e_\alpha)
       \quad(0\le\alpha\le q),
\]
where
\[
 Y_\alpha=\frac{2(h_\alpha+1)}{3p},\quad
 h_\alpha=\min\{\max(l,\alpha),q-\min(l,\alpha)\}.
\]
In particular $Y_\alpha+Y_{q-\alpha}=2c_0$ for $c_0=(p+1)/(3p)$.
\end{lem}
\begin{proof}
For the trivial group the bound follows by taking every $e_\alpha=\codim L$, with $l=0$. After a linear change of coordinates choose the first coordinate direction so that the top homogeneous part is nonzero there. Write $B=\F_p\oplus B'$, $P=|B'|=M/p$. The leading term in the first difference coordinate is a nonzero constant times its $l$th power, independent of the other coordinates. Use the last entry $X$ and the negative difference $Y$ in this coordinate, so the four linear forms are $X+3Y,X+2Y,X+Y,X$. The lowest possible total exponent in this coordinate is $2q-l$, by summing powers. At equality only the specified leading term of $f$ contributes. Up to a common nonzero factor the resulting form is the grouped product of the full indicator on $B'$ with the local form
\[
             [X^qY^q] (X+3Y)^i(X+2Y)^j(X+Y)^k X^\alpha Y^l .
\]
For fixed $\alpha$ write $D_\alpha$ for this three-axis array, supported on $i+j+k=2q-l-\alpha$.

\emph{A matching on each level.} We show that the support of $D_\alpha$ has a fractional matching of mass at least $m_\alpha=2(h_\alpha+1)/3$.
Write $c=q-l-\alpha$. In row $i$ there are $p-|c-i|$ admissible choices of $j$ whenever $|c-i|\le q$. At most $q-\max(l,\alpha)$ of them vanish. Indeed, for $S=2q-l-\alpha-i$ the entry is
\[
 [z^{q-l}](1+3z)^i(1+z)^S\left(1+\frac{z}{1+z}\right)^j .
\]
This is a polynomial in $j$ of degree $q-l$ with leading coefficient $1/(q-l)!$. Interchanging $X,Y$ gives the entry divided by $3^i2^j$ as
\[
 [z^{q-\alpha}](1+z/3)^i(1+z)^S
                           \left(1-\frac{z}{2(1+z)}\right)^j .
\]
This has degree $q-\alpha$ and leading coefficient $(-1/2)^{q-\alpha}/(q-\alpha)!$. Both statements follow by the binomial expansion up to degree $q<p$. Admissible $j$ are distinct modulo $p$.

For $i=\max(0,c)+s$, $0\le s\le h_\alpha$, these counts leave at least $h_\alpha+1-s$ nonzero entries. If $c\ge0$ use $h_\alpha=\max(l,\alpha)$ and $c+h_\alpha\le q$. If $c<0$ use $h_\alpha=c+\max(l,\alpha)$ and $h_\alpha-c\le q$. Each row is a matching between the other two axes because $j+k$ is fixed. Every vertex cover therefore has size at least $h_\alpha+1$. Indeed, if $s$ is the first row in this list whose first label was omitted, its link requires at least $h_\alpha+1-s$ additional vertices.

The fractional matching claim follows by the three-partite case of the covering theorem of Lov\'asz, see \cite{AHK}. Here is the rounding argument. Given nonnegative fractional covering costs, assign the three parts a random permutation of the thresholds
\[
                x,\quad x+1/3,\quad 2/3-2x,
                \qquad x\text{ uniform on }[0,1/3].
\]
Select labels with cost at least their threshold. As the thresholds sum to one, this is a cover. After the permutation each part's threshold is uniform on $[0,2/3]$, so the expected size is at most $3/2$ times the fractional cost. Duality now gives $m_\alpha$.

\emph{Combining the levels.} Filter $L$ by first-coordinate degree. Let $L_\alpha\le K^{B'}$ consist of coefficients of $X^\alpha$ of elements of $L$ of degree at most $\alpha$ in $X$. Write $e_\alpha=\codim(L_\alpha)/P$. Successive projection gives $\sum_\alpha e_\alpha=p\codim L/M$.

For each $\alpha$ with $L_\alpha\ne0$ choose $v\in L_\alpha$ for which the indicator contraction $D$ on $B'$ satisfies $\sigma(D)\ge\dim L_\alpha$, by Corollary~\ref{cor:allW}. Lift $v$ to $u\in L$ with leading term $X^\alpha v$. After contraction, the part of total first-coordinate degree $2q-l-\alpha$ is $D_\alpha\boxtimes D$ up to scalar, and all lower degrees vanish. By Lemma~\ref{lem:frob} its stable rank is a lower bound for the original contraction's stable rank, using degree scaling as in Lemma~\ref{lem:limit}. To estimate it use simultaneous first-coordinate scalings by $K^\times$ on the three axes. They act by a scalar on this form. Since $K$ is algebraically closed, the exponent characters are distinct. Minimizing flags can be taken in bases split by the first exponent. Each edge of the matching on $D_\alpha$ then carries a copy of $D$ in some bases. Multiply its matching of mass at least $\dim L_\alpha$ by the edge mass. The vertex capacities still hold. Thus, denoting the maximum in the statement divided by $M$ by $y$, we have for every $\alpha$, including the zero-space case,
\[
                           y\ge (m_\alpha/p)(1-e_\alpha).
\]

If $2l\le q$, the value $h_\alpha$ is $\alpha$ clipped to $[l,q-l]$. Otherwise it is $q-\alpha$ clipped to $[q-l,l]$. Hence $h_\alpha+h_{q-\alpha}=q$, which proves the last assertion.
\end{proof}

\begin{thm}\label{thm:absolute}
For every nonzero difference weight in Theorem~\ref{thm:diff}, one has
\[
       \prk_K(T_w)\ \ge\big(1-e^{-(p+1)/(3p)}\big)N
                           \ >\ (1-e^{-1/3})N .
\]
\end{thm}
\begin{proof}
Use $H,B,W,r,s$ as in the proof of Theorem~\ref{thm:diff}, with $C_v$ now the contraction of $T_w$ itself. Put $z=(r-s)/N$. Retain the dimensions in the proof of Lemma~\ref{lem:pass} by writing
\[
   F(t)=\frac1N\max_{D\ \text{invariant under }H}
             \bigl(\dim(D\cap W^\perp)-t\dim D\bigr),\qquad 0\le t\le1,
\]
where $D\le(K^G)^*$. This is the maximum of finitely many distinct affine functions, with $F(0)=\codim W/N\le s/N$ and $F(1)=0$. At a differentiability point $0<t<1$ let $d=-F'(t)=\dim D/N$ for a maximizer. The proof of Lemma~\ref{lem:pass} with $\delta=t$ gives a space $L$ with $\dim L\ge(1-d)|B|$. The quotient of $C_{\pi^*u}$ is the contraction of $T_{\bar w}$ by $u$. Putting $v=1-t$, Lemmas~\ref{lem:pass}, \ref{lem:lift} and \ref{lem:coordinate} give
\[
          z\ge vY_\alpha(1-e_\alpha)\quad(0\le\alpha\le q),
                   \qquad \frac1p\sum_\alpha e_\alpha\le d.
\]

The losses $e_\alpha$ can depend on $t$, whereas $Y_\alpha$ do not. Write $\mathbb E_\alpha$ for the uniform average over the $p$ levels. We integrate the bound on $e_\alpha$ over different intervals, choosing the endpoints so the term involving $z$ cancels. Set $u_\alpha=\exp(-Y_\alpha^2/c_0)$. Pointwise at differentiability points,
\[
      -F'(t)\ \ge\
       \mathbb E_\alpha\left[\ind_{\{v\ge u_\alpha\}}
                    \left(1-\frac{z}{vY_\alpha}\right)\right].
\]
Since $\mathbb E_\alpha Y_\alpha=c_0$, integration gives
\[
 \frac rN\ge z+F(0)-F(1)
   \ge z+\mathbb E_\alpha
       \left[1-u_\alpha+\frac{z}{Y_\alpha}\log u_\alpha\right]
   =1-\mathbb E_\alpha u_\alpha.
\]
For each complementary pair write $Y_\alpha=c_0(1+x)$ and $Y_{q-\alpha}=c_0(1-x)$. Then
\[
       \frac{u_\alpha+u_{q-\alpha}}2
        =e^{-c_0(1+x^2)}\cosh(2c_0x)
        \le e^{-c_0}\exp\big((2c_0^2-c_0)x^2\big)\le e^{-c_0}.
\]
Here $\cosh a\le\exp(a^2/2)$ by comparing series, and $c_0\le2/5$. Averaging proves the theorem.
\end{proof}

\begin{cor}\label{cor:orbit}
Let $G=\F_p^n$, $p\ge5$ and $\operatorname{char}K=p$. For a nonzero weight $f(x,d)$ depending also on the initial value, let $b$ be the dimension over $K$ of the span of $f(x+a,d)$ as $a$ varies over $G$. In matching characteristic the partition rank is at least $(1-e^{-(p+1)/(3p)})N/b$.
\end{cor}
\begin{proof}
The translation span contains a nonzero fixed vector by the commuting nilpotents argument in Lemma~\ref{lem:pass}. Its weight depends only on the difference. It is a linear combination of at most $b$ translates of $f$, each obtainable by relabelling the four inputs. Apply Theorem~\ref{thm:absolute} and subadditivity.
\end{proof}

\section{What changes under reweighting?}\label{sec:weights}

We record a characteristic-$p$ test which also applies to longer progressions. It explains a difference between a generic choice of coefficients and the indicator.

\begin{prop}\label{prop:sum}
Let $G=\F_p^n$ with $n\ge1$, $N=p^n$ and $\operatorname{char}K=p$. Let $k\ge3$ and let $T$ be supported on ordered $k$-term progressions.
\begin{enumerate}
\item If $T(x,x+h,\ldots,x+(k-1)h)=w(h)$ with $\sum_h w(h)\ne0$, then $\prk_K(T)=N$.
\item If every diagonal entry is nonzero, multiplying all diagonal entries by a common scalar $u$ gives partition rank $N$ for all but at most $(p-1)N$ scalars in any extension field.
\end{enumerate}
\end{prop}
\begin{proof}
Write $q=p-1$. Introduce variables $Y_{i,a}$ for $1\le i<k$, $a\in G$, and work modulo their $p$th powers. Form
\[
      S_x=\sum_h T(x,x+h,\ldots,x+(k-1)h)
                   \prod_{i=1}^{k-1}Y_{i,x+ih},
 \qquad
      \Phi(T)=\left[\prod_{i,a}Y_{i,a}^{q}\right]\prod_{x\in G}S_x^q .
\]
Equivalently $S_x$ is the sum over \emph{all} remaining labels $y_1,\ldots,y_{k-1}$ of $T(x,y_1,\ldots,y_{k-1})\prod_iY_{i,y_i}$. Apply a partition decomposition in this unrestricted sum, since the summands may separately take nonzero values off the support. If $\prk_K(T)=r$, consider the factor in each term on the side excluding the first axis. On replacing the remaining axis labels by their variables and summing, it contributes a product to $S_x$ with a fixed positive-degree factor independent of $x$. Thus all $S_x$ belong to an ideal generated by $r$ such factors. Each has $p$th power zero, so the $(qr+1)$st power of the ideal is zero. Hence $\Phi(T)\ne0$ implies $r\ge N$.

For part 1 expand according to the multiplicities $m_{x,h}$ of the differences at each $x$. Simultaneous translation of all first labels preserves the monomial condition and the contribution, including its multinomial coefficient. Each nonsingleton orbit contributes zero in $K$. The fixed arrays are exactly $m_{x,h}=m_h$ with $\sum_hm_h=q$. They all contribute since $x\mapsto x+ih$ is a bijection for each $i,h$. Frobenius gives
\[
     \Phi(T)=\sum_{\sum m_h=q}
         \left(\binom{q}{(m_h)_h}\prod_h w(h)^{m_h}\right)^N
       =\left(\sum_h w(h)\right)^{qN}.
\]
For part 2 the coefficient $\Phi$ is a polynomial in $u$ with leading term
$u^{qN}\prod_x T(x,\ldots,x)^q$. Only the diagonal choices can supply that term.
\end{proof}

For the indicator this coefficient is zero. Replacing its diagonal by any constant $\beta\ne1$ gives $\sum_h w(h)=\beta-1$ in characteristic $p$. Combining with Theorem~\ref{thm:main} shows that for four terms and $p\ge5$ every $\beta$, including zero, gives rank $N$ in that characteristic. The exceptional-set bound in part 2 alone may be vacuous over a small finite field.

\begin{cor}\label{cor:distinct}
For $n\ge1$ and $p\ge5$, if a tensor agrees with $A$ on all pairwise distinct inputs and has arbitrary values on the other inputs, its partition rank is at least $p^{n-1}$ over any field.
\end{cor}
\begin{proof}
As in the distinct-input reduction in \cite{KL}, fix the first coordinates of the four variables to $0,1,2,3$ respectively. The remaining tensor is precisely the indicator in dimension $n-1$. Apply Theorem~\ref{thm:main}, using the scalar case if $n=1$.
\end{proof}

For $G=\F_p^n$ and $p\ge5$ over any field, one more consequence concerns nowhere-zero progression weights whose reciprocal on the relation is a sum over $K$ of $b$ products of four one-variable functions. Multiplying by each such product is an axiswise linear operation. Summing the resulting tensors recovers $A$, so the weighted tensor has partition rank at least $N/b$. In particular $b=\exp(o(n))$ suffices to retain the full exponential rate for fixed $p$.

\paragraph{Open question.}
For fixed $p\ge5$ in characteristic $p$, must every faithful weighting of the four-term relation have partition rank $p^{n-o(n)}$? The symmetry in Lemma~\ref{lem:group} is a property of the lowest-degree form of the indicator. Arbitrary weights may change even the first degree that occurs. For example, increasing only the coefficient at the all-zero progression from one to two gives a nonzero evaluation on four constant functions. This explains why the proof does not settle the minimization in \cite{KL}.

\appendix
\section{Additional certificates for orthogonal arrays in characteristic five}\label{app:cert}

Only Theorem~\ref{thm:oa} uses this appendix. For progressions the shorter certificate in Section~\ref{sec:five} suffices. All scalar computations here are in characteristic five, and matching masses are rational numbers. We use $F_t$ from Section~\ref{sec:five} with parameters, possibly repeated, in $K\setminus\{0,1\}$.

\begin{prop}\label{prop:allfive}
For $n\ge2$ and any parameters $t_1,\ldots,t_n$, each prescribed list of $n$ digit parities admits a fourth-axis parameter of those parities giving a semistable contraction of $\boxtimes_i T_{t_i}$.
\end{prop}

A single even digit can be appended to any semistable form by Proposition~\ref{prop:local}. Lemma~\ref{lem:oe} starts a list with one odd and one even digit. Below we show how to append two odd digits to any semistable form, and how to start with three odd digits. Pair off odd digits if their number is even. If it is odd and at least three, start with three and add pairs. If it is one, start with an odd-even pair. Finally add the unused even digits. This proves the proposition once the following two constructions are verified.

\subsection{Two odd digits}

For slopes $x,y$ contract by $h=zw^3-z^3w$. Make any parameter changes required below before choosing flags. A permutation of the three test axes also permutes the axes of the extra semistable factor. The variables $z,w$ denote the two fourth-axis coordinates. Use $\eta(t)=(t-1,t-t^2,-t,1)$. In each of the two coordinates apply the simultaneous quadratic multipliers of Lemma~\ref{lem:group} with the appropriate $\eta(t)$, using the same scalar in both coordinates. The multipliers preserve the form by $\sum_i\eta_i(t)L_i^2=0$. Conjugating by the two reflections gives the corresponding simultaneous exponentials of $\eta_i(t)^{-1}\partial^2$. On the fourth input these operations fix $h$. Indeed $z^2+w^2$ and $\partial_z^2+\partial_w^2$ kill it, and the product of the two truncated exponentials agrees with the exponential of the sum through degree four, its entire range. Total-degree scalings and changing the sign of $w$ simultaneously on the three test axes also preserve the contraction up to scalar.

On test axis $i$ put $A=\sqrt{\eta_i(x)}z$, $B=\sqrt{\eta_i(y)}w$, $u=A+2B$ and $v=A-2B$, using the corresponding digit variables. The minimizing flags of a hypothetical unstable form are invariant under the first coefficients of the two unipotent families, namely $Q=uv$ and $D=4\partial_u\partial_v$. This holds also when the contraction is grouped with another semistable form, on which these operators act trivially.

Number nine blocks $0,\ldots,8$ by the ordered list
\[
     (d,r)=(0,0),(1,0),(1,1),(2,0),(2,1),(3,0),(3,1),(4,0),(4,1).
\]
Block $(d,r)$ has basis
\[
       b_{drj}=(u^d+(-1)^r v^d)(uv)^j,\qquad 0\le j\le4-d .
\]
Together these are a basis by sums and differences of interchanged monomials. Total degree, sign under $w\mapsto-w$, and eigenvalue of $QD$ are $d+2j,(-1)^r,4j(j+d)$. They distinguish every displayed vector. At fixed degree $s$, different $j,k$ give eigenvalue difference $4(j-k)(s-j-k)$, where $s-j-k$ is the average of two distinct admissible $d$'s, hence lies in $\{1,2,3\}$. Each flag subspace consequently splits along these lines. The operators $Q,D$ connect consecutive lines within each block in both directions with nonzero coefficients.

Thus costs must be constant within a block. With an extra semistable factor, each flag subspace splits instead into products of a subspace on that factor with the whole local block, by the same projections and connections. It suffices to give nonnegative masses on triples of nonzero blocks with marginal masses equal to the block dimensions. Indeed, for each such triple fix three displayed basis vectors giving a nonzero entry. In adapted bases on the extra factor the restricted form is a nonzero multiple of that factor. Summing a perfect fractional matching there against the costs, and then weighting by the block masses, would give a strictly positive sum in place of the total cost zero.

\paragraph{Two tables of block masses.}
Each half of the following display is a separate certificate. A row gives the block triple, the three indices $j$, twice the mass, and a factor of the indicated coefficient. Each axis has doubled masses $(10,8,8,6,6,4,4,2,2)$ in either table.
{
\[
\begin{array}{cccc@{\qquad\qquad}cccc}
\multicolumn{4}{c}{\text{Table I}}&\multicolumn{4}{c}{\text{Table II}}\\
\text{blocks}&j&2w&f&\text{blocks}&j&2w&f\\ \hline
016&031&4&B&008&040&2&I\\
052&013&4&C&043&022&4&I\\
080&004&2&D&052&013&4&C\\
102&023&2&A&114&022&1&J\\
160&004&4&C&141&013&1&J\\
172&003&2&C&160&004&4&C\\
205&031&4&B&172&003&2&C\\
213&022&2&U&224&022&3&K\\
217&030&2&B&235&021&4&L\\
321&013&2&U&242&013&1&K\\
334&012&1&A&304&022&2&M\\
338&020&2&E&316&021&4&N\\
343&012&1&A&403&022&2&I\\
433&012&1&A&411&013&3&J\\
444&012&5&F&422&013&1&K\\
520&004&4&G&520&004&4&G\\
601&013&4&G&601&013&2&G\\
721&003&2&G&631&003&2&O\\
833&002&2&H&787&000&2&P\\
&&&&800&004&2&M
\end{array}
\]}
Write $s=x+y$ and $t=xy$. The letters in the tables denote
\[
\begin{array}{lll}
 A=y-x & B=y+2x & C=y-2x+t\\
 D=s-2t & E=1+t & F=(y-x)(1+2s+t)\\
 G=1+y-2x & H=1+2s+3t & I=s\\
 J=y+2x+3t-x^2 & K'=y+2y^2+3x+4t & L=y-x+t\\
 M=1+2s & N'=1+y-x & O=1+3x+t\\
 P=1+s+3t & U=1 .
\end{array}
\]
The bare letters $K,N$ in the table refer to $K',N'$ here.

For an explicit polynomial check let $c_i(a,b)$ be the coefficient of $A^a B^b$ in the selected vector on axis $i$ in the coordinates before the table. All its terms have the same separate parities in $A,B$. After cancelling the common square-root factors, compute
\[
 \sum_{\mathbf a,\mathbf b}
 \left(\prod_{i=1}^3 c_i(a_i,b_i)
 \eta_i(x)^{\lfloor a_i/2\rfloor}\eta_i(y)^{\lfloor b_i/2\rfloor}\right)
 \big[F_x(\mathbf a,1)F_y(\mathbf b,3)-F_x(\mathbf a,3)F_y(\mathbf b,1)\big].
\]
Put $R=x(x-1)$ and $S=y(y-1)$. Expanding gives the listed polynomial times $R^2S^2$ and the respective scalar in row order,
\[
\begin{array}{c|l}
\mathrm{I}&3,4,4,3,4,3,2,2,1,3,3,2,3,3,3,4,1,2,4\\
\mathrm{II}&1,3,4,4,1,4,3,3,2,2,1,3,3,4,3,4,1,1,2,2.
\end{array}
\]
There are further factors $x,y-1,1/(RS)$ for rows $213,321,444$ of Table I respectively, and $1/R,1/S$ for rows labelled $J,K$ in Table II. All these factors are nonzero.

\paragraph{Choosing a table.}
Use the simultaneous parameter changes of Section~\ref{sec:five} and the swap of $x,y$ (which changes $h$ only by sign after swapping digits). Suppose first that $F\ne0$. Set $T=1-s+2t$. Simultaneous substitution $z\mapsto1/(1-z)$ cyclically permutes the zero sets of each of $(E,H,T)$, $(D,I,M)$ and $(B,G,C)$, preserving $F\ne0$. At most one of $E,H,T$ can vanish, since vanishing of any two forces $s^2=4t$. If one vanishes rotate to $T=0$, where $D=1$. Otherwise rotate to $D\ne0$, possible since $I,M$ cannot both vanish. Thus $D,E,H$ are nonzero. If one of $B,G,C$ vanishes, swapping $x,y$ makes all three nonzero. It suffices to check $B=0$ since the swap commutes with the rotation. Then $y=-2x$ and the swapped values are $2x,1,xy$. So Table I works.

If $F=0$, use Table II. When $x=y$ its factors other than $P=3(x^2-x+2)$ are nonzero by substitution. When necessary take reciprocals since $x^2-x+2$ and $1-x+2x^2$ are coprime. If $x\ne y$, we have $y=-(1+2x)/(2+x)$ with $x\notin\F_5$, since $2,3,4$ would give $y=0$, no solution, and $y=1$ respectively. Substituting in Table II and clearing denominators gives, apart from prime-field roots, only the possible factors
\[
                  (x^2-2x-1)(x^2+2)(x^2+x+2).
\]
They come respectively from $C,N$, from $L,G$, and from $O$. This product is coprime to its image under $x\mapsto1-x$ by comparison of the six irreducible quadratics. The simultaneous change $x,y\mapsto1-x,1-y$ preserves $1+2s+t=0$, so it avoids all exceptions if needed. This proves the two-odd construction.

\subsection{Three odd digits}

Take $h=z_1z_2z_3+z_1^3z_2^3z_3^3$. Use simultaneous scalings of monomials by $\prod_i u_i^{a_i}$ with $(u_1u_2u_3)^2=1$. Two characters agree exactly when the exponent vectors differ by a multiple of $2\mathbf1$. Label each character block by its least word $a$ and write $n_a$ for its dimension. The basis consists of the words $a+2j\mathbf1$ for $0\le j<n_a$. Thus $000$ is the unique block of dimension three. The other words with $\min a<2$ and $\max a\le2$ label 25 planes, and those with $\min a<2$ and $\max a>2$ label 72 lines.

Use Table III if the parameters can all avoid $\{0,1,3,4\}$ by the simultaneous changes of Section~\ref{sec:five}. In particular this covers at most one distinct prime-field parameter among the three. Otherwise use Table IV, permuting the digits so that $t_i\notin\{0,1,i+1\}$ for $i=1,2,3$. Indeed a repeated value can occupy the two positions that allow it, and three distinct prime-field values can be cyclically deranged.

For actual words the coefficient in the original axis order is
\[
         C(a,b,c)=\sum_{d=1,3}\ \prod_{i=1}^3 F_{t_i}(a_i,b_i,c_i,d).
\]
A row starts with integers $m,h_0$, followed by block labels in cyclic order of the test axes starting at $h_0$ (numbered from zero). In the following rules use the coefficient $C$ after restoring its arguments to the original axis order. Abbreviate $a+2i\mathbf1$ by $a[i]$.

\begin{enumerate}
\item For labels $a,b,c$, we have $n_a=n_b=n\in\{1,2\}$ and $n_c=1$. Form the square matrix with entries $C(a[i],b[j],c)$ for $0\le i,j<n$. Its determinant term covers every coordinate of $a,b$ once and the line $c$ a total of $n$ times.
\item For $a,b_1,c_1,\ldots,b_n,c_n$ with $n=n_a\in\{2,3\}$ all $b_j,c_j$ are lines. Use $(C(a[i],b_j,c_j))_{0\le i<n,\,1\le j\le n}$. A determinant term covers every coordinate of $a$ once and each listed line once, with repetitions.
\end{enumerate}

Split mass $m/2$ equally among the following expansions of that row, counting repetitions. In Table III permute the three digits arbitrarily and independently permute the three test axes fixing axis zero. In Table IV use the same permutation on digits and test axes. Precisely, with digit permutation $\rho$ replace each word by $(a_{\rho(i)})_i$, and with axis permutation $\pi$ place the original argument $j$ in position $\pi^{-1}(j)$. In both tables also choose whether to replace every block label $a$ by $(6-2n_a)\mathbf1-a$. Thus a row produces 24 or 12 contributions respectively. These operations enumerate entries to be checked at the given parameters.

{\setlength{\arraycolsep}{1.45pt}
\[
\begin{array}{rrrrrrrrr@{\quad\quad}rrrrrrrrr}
\multicolumn{9}{c}{\text{Table III}}&\multicolumn{9}{c}{\text{Table IV}}\\
m&h_0&\multicolumn{7}{c}{\text{labels}}&m&h_0&\multicolumn{7}{c}{\text{labels}}\\ \hline
12&0&001&012&320&&&&&10&0&301&131&123&&&&\\
1&0&002&010&321&&&&&3&0&001&002&330&&&&\\
2&0&002&030&301&141&412&&&3&0&001&012&320&&&&\\
5&0&011&022&300&&&&&5&0&001&030&302&421&133&&\\
4&0&011&203&341&213&331&&&1&0&001&300&032&421&133&&\\
3&0&011&213&331&214&330&&&6&0&002&011&320&&&&\\
7&0&012&020&301&&&&&12&0&010&022&301&&&&\\
2&0&012&103&440&113&430&&&3&0&011&022&300&&&&\\
3&0&012&113&430&213&330&&&1&0&011&103&441&104&440&&\\
9&0&022&001&310&&&&&6&0&011&140&404&141&403&&\\
2&0&111&003&441&013&431&&&1&0&011&143&401&144&400&&\\
2&0&000&114&441&124&431&013&320&1&0&011&204&340&304&240&&\\
3&1&001&032&300&440&114&&&8&0&012&021&300&&&&\\
8&1&001&114&440&124&430&&&2&0&012&132&411&142&401&&\\
3&1&001&140&414&440&114&&&6&0&012&402&141&412&131&&\\
12&1&002&340&213&440&113&&&12&0&022&123&410&133&400&&\\
24&1&011&401&143&402&142&&&4&0&100&210&023&&&&\\
12&1&012&113&430&123&420&&&8&0&100&103&130&024&431&&\\
4&1&111&004&440&014&430&&&10&0&101&014&440&114&340&&\\
2&1&000&114&441&144&411&003&330&2&0&101&213&241&214&240&&\\
2&1&000&114&441&144&411&033&300&2&0&101&240&214&241&213&&\\
&&&&&&&&&4&0&101&410&044&420&034&&\\
&&&&&&&&&3&0&102&032&421&132&321&&\\
&&&&&&&&&2&0&102&213&240&313&140&&\\
&&&&&&&&&1&0&111&004&440&014&430&&\\
&&&&&&&&&5&0&111&104&340&204&240&&\\
&&&&&&&&&6&0&000&114&441&124&431&023&310
\end{array}
\]}
The following counts give the sizes of the finite checks over $\F_5[t_1,t_2,t_3]$.
\[
\begin{array}{l|rrrr}
 &1\times1&\text{two planes}&\text{one plane}&\text{one three-space}\\ \hline
 \mathrm{III}&0&120&312&72\\
 \mathrm{IV}&12&84&216&12
\end{array}
\]
Every determinant is a nonzero scalar times powers of the excluded linear factors. Each of the $3\cdot98$ blocks has load one in its individual coordinates. The following algorithm checks both statements.

\begin{quote}
For each row and each of its $g$ expansions ($g=24$ or $12$), form the specified matrix, starting at the indicated axis $h_0$ before permuting. Compute its determinant $P$ as the sum of signed products over permutations. Check $P\ne0$. For each $i$ and each excluded $a$, while $P|_{t_i=a}=0$ replace $P$ by $P/(t_i-a)$. Check that the remaining total degree is zero. Add $m/(2g)$ to the load of each indicated block occurrence, repeating the last line $n$ times in the first rule. Check all loads are one.
\end{quote}

The matrices remain invertible in arbitrary bases within the character blocks. Take a nonzero determinant term for each expansion, assigning mass $m/(2g)$ to \emph{each} of its edges. These choices give a fractional perfect matching in every adapted basis, so Lemma~\ref{lem:flag} proves semistability, completing Proposition~\ref{prop:allfive}.

\section*{Disclosure of AI assistance}
OpenAI Codex was used extensively in developing the arguments, searching for counterexamples and related work, constructing and checking finite certificates, and writing and revising the manuscript. The finite witnesses and the rules for checking them are included in the text. No correctness claim relies on a numerical optimizer or an unreported search.

\end{document}